\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Operators with invariant subspaces do not form a Borel set},pdfauthor={Tejasvi Singh Tomar}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\N}{\mathbb{N}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\Path}{\mathcal{C}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\cat}{{}^\frown}
\newcommand{\seg}{\sqsubseteq}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\DeclareMathOperator{\Lat}{Lat}
\DeclareMathOperator{\Alg}{Alg}

\DeclareMathOperator{\dist}{dist}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{question}[theorem]{Question}
\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}[mainthm]{Corollary}
\numberwithin{equation}{section}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Operators with invariant subspaces do not form a Borel set]{Operators with invariant subspaces\\ do not form a Borel set}
\author{Tejasvi Singh Tomar}
\date{}

\begin{document}

\begin{abstract}
We show that the set of all bounded operators on $\ell^2$ that have a nontrivial closed invariant subspace is not a Borel set, for the Borel structure given by the weak operator topology. More precisely, it is a complete analytic set. The same is true for nontrivial hyperinvariant subspaces, and for quasinilpotent operators. Hence there is no Borel map that assigns a nontrivial closed invariant subspace to every operator that has one, and no countable list of Borel conditions describes exactly the operators with such a subspace. For every separable Banach space with a complemented subspace isomorphic to $\ell^2$, for instance for $L^p[0,1]$ with $1<p<\infty$, the operators with a nontrivial closed invariant subspace also do not form a Borel set. For every finite lattice $L$ with at least two elements the operators $T$ for which the lattice $\Lat T$ of all closed invariant subspaces is isomorphic to $L$ form a complete coanalytic set. The same holds for the unicellular operators and for the operators $T$ for which $\Lat T$ is finite, countable, distributive or modular. The set of all reflexive operators is not Borel. For the proof we assign to every tree on $\N$, continuously for the operator norm, a quasinilpotent operator whose nontrivial closed invariant subspaces correspond to the infinite branches of the tree. An effective version of the construction gives a computable operator that has nontrivial closed invariant subspaces, but none with a hyperarithmetic projection.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $T$ be a bounded operator on $\ell^2$, and let $\Lat T$ be the lattice of all closed subspaces of $\ell^2$ that are invariant under $T$. A closed subspace is \emph{nontrivial} if it is different from $0$ and from the whole space. An operator without nontrivial closed invariant subspaces was recently constructed in \cite{A5}; we call such operators \emph{transitive}. So one can ask which operators have a nontrivial closed invariant subspace. Many sufficient conditions are known, see \cite{RR73}. We show that there is no necessary and sufficient condition of a countable nature.

The algebra $\cB(\ell^2)$ of all bounded operators on $\ell^2$ has a natural Borel structure, the $\sigma$-algebra generated by the weak operator topology. The strong operator topology gives the same Borel sets. Conditions on $T$ that are expressed by the matrix entries of $T$ and by countable operations define Borel sets; examples are compactness, quasinilpotency and conditions on the growth of the norms $\|T^n\|$. A subset of a Polish space, that is, of a separable completely metrizable space, is \emph{analytic} if it is the image of a Polish space under a continuous map, and it is \emph{coanalytic} if its complement is analytic. The closed balls in $\cB(\ell^2)$ with center $0$ are Polish spaces for the strong operator topology, and we call a subset of $\cB(\ell^2)$ analytic or coanalytic if its intersections with all these balls have this property. All facts from descriptive set theory that we use can be found in \cite{Kec95}. By a theorem of Souslin a set is a Borel set if and only if it is analytic and coanalytic. Grivaux, Matheron and Menet \cite{GMM21a} noted that the contractions with a nontrivial closed invariant subspace form an analytic set. Indeed, the condition $TP=PTP$ defines a Borel set of pairs consisting of an operator $T$ and an orthogonal projection $P$, and the set in question is the image of a Borel set of such pairs under the map $(T,P)\mapsto T$.

We say that $\cX\subseteq\cB(\ell^2)$ is \emph{complete analytic}, or $\boldsymbol\Sigma^1_1$-complete, if it is analytic and if for every analytic subset $A$ of a zero-dimensional Polish space $Y$ there is a map $f:Y\to\cB(\ell^2)$, continuous for the operator norm and with bounded range, such that $A=\{y\in Y:f(y)\in\cX\}$. \emph{Complete coanalytic} sets are defined in the same way; they are the complements of the complete analytic sets. Since there are analytic sets that are not Borel, a complete analytic set is neither a Borel set nor coanalytic. A closed subspace is \emph{hyperinvariant} for $T$ if it is invariant under all bounded operators that commute with $T$.

\begin{mainthm}\label{thm:A}
The set of all operators on $\ell^2$ that have a nontrivial closed invariant subspace is complete analytic. The same is true for the set of all operators that have a nontrivial hyperinvariant subspace, and for the intersections of these two sets with the set of all quasinilpotent operators. None of these sets is a Borel set, and none of them is a Borel subset of $\cB(\ell^2)$ for the norm topology.
\end{mainthm}

Theorem~\ref{thm:A} has the following consequences. The set $\cP$ of all orthogonal projections on $\ell^2$ carries the strong operator topology, and we identify a closed subspace with the orthogonal projection onto it.

\begin{maincor}\label{cor:B}
Let $\cN$ be the set of all operators on $\ell^2$ that have a nontrivial closed invariant subspace.
\begin{enumerate}[label=(\alph*)]
\item There is no Borel map $f:\cN\to\cP$ such that $f(T)$ is a nontrivial element of $\Lat T$ for every $T\in\cN$.
\item Let $\cN_1,\cN_2,\dots$ be Borel subsets of $\cN$, or more generally coanalytic subsets. There is a quasinilpotent operator in $\cN$ that does not belong to any of the sets $\cN_k$.
\item Let $\cX$ be an analytic set of transitive operators. There is a quasinilpotent transitive operator that is not similar to any element of $\cX$.
\end{enumerate}
\end{maincor}

So even countably many Borel conditions, each of which is sufficient for the existence of a nontrivial closed invariant subspace, do not cover all operators with such a subspace. By~(c) the transitive operators are not, up to similarity, the members of a Borel family of models. Theorem~\ref{thm:A} also shows that $T\mapsto\Lat T$ is not a Borel map to the space of all closed subsets of $\cP$ with the Effros Borel structure, since $\cN$ is the set of all $T$ for which $\Lat T$ meets the open set $\cP\setminus\{0,1\}$. On the other hand, by the theorem of Jankov and von Neumann there is a map $f$ as in~(a) that is measurable for the $\sigma$-algebra generated by the analytic sets. Measurable choices in connection with the invariant subspace problem were already considered by Azoff and Gilfeather \cite{AG74}.

Theorem~\ref{thm:A} can be transferred to other Banach spaces. For a separable Banach space $X$ we use the Borel structure of the algebra $\cB(X)$ of all bounded operators on $X$ that is given by the strong operator topology.

\begin{mainthm}\label{thm:X}
Let $X$ be a separable Banach space that has a complemented subspace isomorphic to $\ell^2$, for instance $X=L^p[0,1]$ with $1<p<\infty$. The set of all operators on $X$ that have a nontrivial closed invariant subspace is analytic, but it is not coanalytic, and hence not a Borel set. The set of all operators on $X$ that have a nontrivial hyperinvariant subspace is not coanalytic either. Both statements remain true if only quasinilpotent operators are considered.
\end{mainthm}

In $L^p[0,1]$, $1<p<\infty$, the closed linear span of the Rademacher functions is a subspace of this kind. The transfer from $\ell^2$ to $X$ uses a factorization method of Marshall \cite{Mar26}, who constructed transitive operators on these spaces $X$. For other kinds of invariant subspaces the situation is different from that in Theorem~\ref{thm:A}.

\begin{proposition}\label{prop:borel}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item The set of all operators on $\ell^2$ that have an eigenvector and the set of all operators that have a nontrivial reducing subspace are Borel sets.
\item There is a Borel map $f$ from the set of all nonzero compact operators on $\ell^2$ to $\cP$ such that $f(T)$ is a nontrivial element of $\Lat T$ for every $T$.
\end{enumerate}
\end{proposition}

By~(a) and duality also the operators with a nontrivial closed invariant subspace of finite dimension or finite codimension form a Borel set. By a theorem of Aronszajn and Smith \cite{AS54}, which goes back to von Neumann for Hilbert spaces, every compact operator has a nontrivial closed invariant subspace; part~(b) says that such a subspace can be found in a Borel way.

An operator is \emph{unicellular} if $\Lat T$ is totally ordered. For a set $\mathcal E$ of closed subspaces let $\Alg\mathcal E$ be the algebra of all bounded operators that leave all elements of $\mathcal E$ invariant, and let $\cW(T)$ be the closure of the set of all polynomials in $T$ in the weak operator topology. The operator $T$ is \emph{reflexive} if $\Alg\Lat T=\cW(T)$.

\begin{mainthm}\label{thm:C}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every finite lattice $L$ with at least two elements the set of all operators $T$ on $\ell^2$ for which $\Lat T$ is isomorphic to $L$ is complete coanalytic.
\item The set of all unicellular operators is complete coanalytic. The same is true for the set of all operators $T$ for which $\Lat T$ is finite, and also if `finite' is replaced by `countable', `compact for the strong operator topology', `distributive' or `modular'.
\item The set of all reflexive operators is not coanalytic, and hence not a Borel set.
\end{enumerate}
\end{mainthm}

For the lattice with two elements~(a) says that the transitive operators form a complete coanalytic set. The theorem remains true if only quasinilpotent operators $T$ are considered.

\subsection*{Trees}
Let $\N=\{0,1,2,\dots\}$. A \emph{tree} is a set $\tau$ of finite sequences in $\N$ that contains the empty sequence and with each sequence all its initial segments. An infinite sequence $x\in\N^\N$ is an \emph{infinite branch} of $\tau$ if all its finite initial segments belong to $\tau$, and $[\tau]$ is the set of all infinite branches of $\tau$. The set $[\tau]$ is closed in $\N^\N$, and every closed subset of $\N^\N$ has this form. The set $\Tr$ of all trees is a closed subset of the compact metrizable space of all sets of finite sequences. The set of all trees with an infinite branch is the standard example of a complete analytic set. We construct an operator $T_\tau$ whose nontrivial closed invariant subspaces correspond to the infinite branches of $\tau$. If $L$ is a finite lattice with the least element $\bot$ and the greatest element $\top\ne\bot$, and if $S$ is a set, let $L\sqcup S$ be the disjoint union of $L$ and $S$, ordered such that $\bot<s<\top$ for all $s\in S$ and that $s$ is not comparable with any other element of $L\sqcup S$. This is a lattice, and $L$ is a sublattice of it. We write $(i)\cat s$ for the sequence with the first entry $i$ that is continued by $s$.

\begin{mainthm}\label{thm:D}
Let $L$ be a finite lattice with at least two elements. There is a map $\tau\mapsto T_\tau$ from $\Tr$ to the set of all quasinilpotent contractions on $\ell^2$, continuous for the operator norm, such that the following holds for every $\tau\in\Tr$ and $T=T_\tau$.
\begin{enumerate}[label=(\alph*)]
\item There is an isomorphism $z\mapsto\HH_z$ of the lattice $L\sqcup[\tau]$ onto $\Lat T$. The map $x\mapsto\HH_x$ is a homeomorphism of $[\tau]$ onto a closed subset of $\Lat T$, for the strong operator topology of the orthogonal projections. If $z<z'$, then $\HH_{z'}\ominus\HH_z$ has infinite dimension.
\item Every bounded operator that commutes with $T$ is the limit of a sequence of polynomials in $T$ for the strong operator topology. In particular, every element of $\Lat T$ is hyperinvariant.
\item Let $s\in\N^\N$. If the three sequences $x_i=(i)\cat s$, $i=0,1,2$, belong to $[\tau]$, then $\Alg\{\HH_{x_0},\HH_{x_1},\HH_{x_2}\}=\cW(T)$, and in particular $T$ is reflexive.
\end{enumerate}
\end{mainthm}

For $L=\{\bot,\top\}$ the operator $T_\tau$ has a nontrivial closed invariant subspace if and only if $\tau$ has an infinite branch. Together with the upper bounds in Section~\ref{sec:borel} this gives Theorem~\ref{thm:A}. For a fixed set $[\tau]$ and $L=\{\bot,\top\}$ part~(a) is a special case of the main theorem of \cite{Tom26d}, by which every Polish space is homeomorphic to the space of the nontrivial closed invariant subspaces of an operator on $\ell^2$. But in \cite{Tom26d} the set $[\tau]$ must be known, and here the main point is that $T_\tau$ depends continuously on $\tau$, although one cannot see in a Borel way whether $[\tau]$ is empty.

\subsection*{Computable operators}
An operator $T$ on $\ell^2$ is \emph{computable} if its matrix $(\ip{Te_j}{e_i})$ for the standard basis $e_1,e_2,\dots$ is computable, that is, if there is an algorithm that computes from $i,j\ge1$ and $k\in\N$ a complex number with rational real and imaginary parts whose distance from $\ip{Te_j}{e_i}$ is at most $2^{-k}$. If this is possible with a function of $i,j,k$ that is hyperarithmetic, we call $T$ hyperarithmetic. The hyperarithmetic functions, see \cite{Sac90}, form a class that is much larger than the class of all computable functions and contains, for instance, all functions that can be defined by formulas with quantifiers over natural numbers.

\begin{mainthm}\label{thm:E}
There is a computable quasinilpotent operator $T$ on $\ell^2$ that has nontrivial closed invariant subspaces, but the orthogonal projection onto a nontrivial closed invariant subspace of $T$ is never hyperarithmetic.
\end{mainthm}

\subsection*{The idea of the proof}
The operator $T$ is a limit of operators $S_n$ on finite-dimensional spaces $E_n$. At time $n$ there is a finite lattice $\cL_n=L\sqcup V_n$, whose elements we call labels, and every label $v$ corresponds to an invariant subspace of $S_n$. The space $E_{n+1}$ contains many copies of $E_n$, and in different copies a label $v\in V_{n+1}$ can correspond to different labels in $V_n$. If a label at a late time $m$ is followed back to the time $n$ through a randomly chosen sequence of copies, we obtain a random label in $V_n$, its ancestor.

The labels in $V_n$ belong to the nodes of $\tau$ that have been born up to the time $n$. When a node $t$ is born, it has only one label. So all later labels that belong to $t$, or to a node that extends $t$, have the same ancestor at this time. If $x$ is an infinite branch of $\tau$, this happens infinitely often, and therefore the projections that correspond to $x$ converge to the projection onto an invariant subspace $\HH_x$. On the other hand, a node through which no infinite branch passes must not give an invariant subspace, but at no finite time do we know whether this is the case. So we let every node wait: after its birth it has two labels at every time, and in half of the copies these two labels are exchanged. Then the ancestors of the two labels at an earlier time $n$ after the birth are different from each other along every sequence of copies, and each of the two labels at the time $n$ is the ancestor of a given late label along half of these sequences. Suppose that a vector $u$ is almost contained in the subspaces that correspond to late labels of $t$. Then it is almost contained in the subspaces that correspond to both labels, and in every copy of $E_n$ these two labels correspond to two subspaces with intersection $0$. So the components of $u$ in the copies of $E_n$ are almost $0$ in the mean, and hence the orthogonal projection of $u$ onto $E_n$ is almost $0$. Since this is true for all large $n$, we get $u=0$. Hence a waiting node does not produce an invariant subspace, but it can still have successors at any later time.

\subsection*{Relation to earlier work}
The construction of transitive operators in \cite{A5} was developed further by Liu and Guo \cite{LG26}, who realized all finite lattices with at least two elements as $\Lat T$, and by Yuan and Ren \cite{YR26}. The step from $E_n$ to $E_{n+1}$ is that of \cite{Tom26c}, where all lattices are characterized that are compact in the strong operator topology and of the form $\Lat T$; it contains ideas of all these papers, and the credits are given there in detail. We quote it in Section~\ref{sec:step} without repeating its proof. What is new here is the choice of the labels, the lemma on waiting nodes (Lemma~\ref{lem:wait}) and the dependence on the tree. We are not aware of earlier results on the question whether the operators with a nontrivial closed invariant subspace form a Borel set. The manuscripts \cite{A5,LG26,Mar26,Tom26c,Tom26d,YR26} have not been refereed. In the proofs we use from them only \cite[Proposition~4.6]{Tom26c} and parts of \cite[Section~3]{Tom26c}.

Descriptive set theory has been applied to operators in several ways. Kaufman \cite{Kau84} showed that every bounded analytic subset of the plane is the point spectrum of an operator on a Banach space. Yahdi \cite{Yah09} studied the complexity of sets of operators from ergodic theory; the super-ergodic operators form a coanalytic set, which is a Borel set for some Banach spaces. Descriptive complexity of sets of hypercyclic operators was investigated by Grivaux, Matheron and Menet \cite{GMM21b}, and in \cite{GMM21a} the same authors studied the question whether a typical contraction on $\ell^p$, in the sense of Baire category, has a nontrivial closed invariant subspace. For classes of Banach spaces see Bossard \cite{Bos02}.

\subsection*{Conventions}
Operators are bounded and linear, Hilbert spaces and Banach spaces are complex, and inner products are linear in the first variable. For a polynomial $q(z)=\sum_jq_jz^j$ let $|q|_1=\sum_jj|q_j|$. Then
\begin{equation}\label{eq:price}
\|q(A)-q(B)\|\le|q|_1\|A-B\|\qquad\text{if }\|A\|,\|B\|\le1 .
\end{equation}
The set of all infinite sequences $\N^\N$ has the product topology.

\section{Trees and labels}\label{sec:trees}

\subsection{Birth times}
For a finite sequence $t$ and a finite or infinite sequence $s$ in $\N$ we write $t\seg s$ if $t$ is an initial segment of $s$. The \emph{predecessor} of a finite sequence $t\ne\emptyset$ is its longest proper initial segment. We fix a partition of the set of all finite sequences into finite sets $\mathsf B_0=\{\emptyset\},\mathsf B_1,\mathsf B_2,\dots$ with the following properties.
\begin{enumerate}[label=(B\arabic*)]
\item\label{b1} For $n\ge1$ the predecessors of the elements of $\mathsf B_n$ belong to $\mathsf D_{n-1}=\mathsf B_0\cup\dots\cup\mathsf B_{n-1}$.
\item\label{b2} For $n\ge1$ the set $\mathsf B_n$ either consists of one sequence, whose first entry is at least $3$, or it is of the form $\{(0)\cat s,(1)\cat s,(2)\cat s\}$ with a finite sequence $s$.
\end{enumerate}
To obtain such a partition we enumerate the empty sequence and all finite sequences whose first entry is different from $1$ and $2$ in such a way that the predecessor of each sequence comes before it, and we replace every sequence of the form $(0)\cat s$ by the three sequences in~\ref{b2}. The form of the sets with three elements is needed only for Theorem~\ref{thm:D}(c). By~\ref{b1} every set $\mathsf D_n$ is a finite tree, and no element of $\mathsf B_n$ is a proper initial segment of an element of $\mathsf D_n$. If $t\in\mathsf B_n$, we call $n(t)=n$ the \emph{birth time} of $t$.

Let $\tau$ be a tree. For $s\in\tau\cup[\tau]$ and $n\ge0$ let $r_n(s)$ be the longest initial segment of $s$ that belongs to $\mathsf D_n$. So $r_n(s)\in\tau\cap\mathsf D_n$ and
\begin{equation}\label{eq:rr}
r_n(r_m(s))=r_n(s)\qquad(n\le m).
\end{equation}
For $x\in[\tau]$ let $\mathsf N(x)$ be the set of all $n$ for which $\mathsf B_n$ contains an initial segment of $x$. This set is infinite, and $n(r_n(x))=n$ for $n\in\mathsf N(x)$.

\subsection{Labels}\label{ss:labels}
Let $L$ be a finite lattice with the least element $\bot$ and the greatest element $\top\ne\bot$. For $t\in\tau$ and $n\ge n(t)$ let
\[
V_n(t)=\begin{cases}\{(t,n,1)\}&\text{if }n=n(t),\\\{(t,n,1),(t,n,2)\}&\text{if }n>n(t),\end{cases}\qquad V_n=\bigcup_{t\in\tau\cap\mathsf D_n}V_n(t),\qquad\cL_n=L\sqcup V_n .
\]
The elements of the finite lattice $\cL_n$ are called \emph{labels}, and those of $V_n(t)$ are the labels that belong to $t$ at the time $n$. When $t$ is born, it has only one label, and at every later time it has two labels. If $v\ne v'$ are elements of $V_n$, then $v\wedge v'=\bot$ and $v\vee v'=\top$.

Let $\cA_{n+1}$ be the finite set of all maps $\alpha:V_{n+1}\to V_n$ such that for all $t\in\tau\cap\mathsf D_{n+1}$
\begin{equation}\label{eq:maps}
\alpha(V_{n+1}(t))\subseteq V_n(r_n(t)),\qquad\text{and }\alpha\text{ is injective on }V_{n+1}(t)\text{ if }n(t)<n .
\end{equation}
So the only label of a node that is born at the time $n+1$ is mapped to a label of its predecessor, and both labels of a node that is born at the time $n$ are mapped to its only label at this time. Every other node $t\in\tau\cap\mathsf D_{n+1}$ has two labels at the times $n$ and $n+1$, and $\alpha$ maps the set $V_{n+1}(t)$ bijectively onto $V_n(t)$ in one of the two possible ways. For $\alpha\in\cA_{n+1}$ let $\varphi_\alpha:\cL_{n+1}\to\cL_n$ be the map that is the identity on $L$ and agrees with $\alpha$ on $V_{n+1}$. This map is increasing, that is, it preserves the order $\le$, and $\varphi_\alpha(\bot)=\bot$, $\varphi_\alpha(\top)=\top$. For a finite set we always use the uniform distribution. Then
\begin{equation}\label{eq:unif}
\text{for }v\in V_{n+1}(t)\text{ the random label }\alpha(v)\text{ is uniformly distributed on }V_n(r_n(t)),
\end{equation}
because $\cA_{n+1}$ is mapped onto itself if all its elements are composed with the permutation of $V_n$ that exchanges the two labels of one node.
Note that $V_n$ depends only on $\tau\cap\mathsf D_n$, and $\cA_{n+1}$ only on $\tau\cap\mathsf D_{n+1}$.

\section{The step}\label{sec:step}

In this section we describe the finite-dimensional step of the construction. Let $\cL$ be a finite lattice with the least element $\bot$ and the greatest element $\top\ne\bot$, and let $\Omega(\cL)=\{(i,j)\in\cL\times\cL:i\not\le j\}$. An \emph{array} over $\cL$ is a finite-dimensional Hilbert space $E$ with a decomposition $E=\dot\sum_{(i,j)\in\Omega(\cL)}E_{ij}$ into a direct sum of subspaces, which need not be orthogonal to each other. The subspaces $E_{ij}$ are called \emph{blocks}. Arrays were introduced by Yuan and Ren \cite{YR26}. For $a\in\cL$ let
\[
E_-[a]=\dot{\sum_{i\le a}}\,E_{ij},\qquad E_+[a]=\dot{\sum_{a\not\le j}}\,E_{ij}.
\]
If $i\le a$ and $i\not\le j$, then $a\not\le j$; hence $E_-[a]\subseteq E_+[a]$. Both spaces increase with $a$, they are $0$ for $a=\bot$ and $E$ for $a=\top$. Let $\mathsf R_i$ be the projection of $E$ onto the sum of the blocks in the row $i$, and $\mathsf C_j$ the projection onto the sum of the blocks in the column $j$, both along the sum of all other blocks. So $\sum_i\mathsf R_i=\sum_j\mathsf C_j=1$, and $\mathsf R_\bot=\mathsf C_\top=0$.

A \emph{level} over $\cL$ is an array $E$ over $\cL$ with an operator $S$ on $E$ such that $\|S\|<1$, all blocks have the same dimension $d\ge3$, every block is invariant under $S$, and the restriction of $S$ to every block is nilpotent and has a cyclic vector. Let $\cJ(E)$ be the set of all operators $G$ on $E$ that leave every block $E_{ij}$ invariant and act on it as $g_{ij}(S|_{E_{ij}})$ with a polynomial $g_{ij}\in z^2\C[z]$, and let $\cJ(E)_1=\{G\in\cJ(E):\|G\|\le1\}$. We write $E'\ominus F$ for the orthogonal complement of a subspace $F$ of $E'$.

\begin{proposition}\label{prop:step}
Let $(E,S)$ be a level over $\cL$, let $\cL'$ be a finite lattice with $\bot\ne\top$, let $\cA$ be a nonempty finite set, and let $\varphi_\alpha:\cL'\to\cL$, $\alpha\in\cA$, be increasing maps with $\varphi_\alpha(\bot)=\bot$ and $\varphi_\alpha(\top)=\top$. Let $\sigma\in\{-,+\}$ and $0<\varepsilon<1$. Put $\cK=\{1,2\}\times\cA$ and $\varphi_\kappa=\varphi_\alpha$ for $\kappa=(i,\alpha)\in\cK$. There are a level $(E',S')$ over $\cL'$ whose blocks have a larger dimension than those of $E$, isometries $I_\kappa:E\to E'$, $\kappa\in\cK$, whose ranges are orthogonal to each other and do not span $E'$, and numbers $C,\mu>0$ with the following properties, where
\[
\iota=|\cK|^{-1/2}\sum_{\kappa\in\cK}I_\kappa,\qquad\Gamma(G)=\sum_{\kappa\in\cK}I_\kappa GI_\kappa^*\quad(G\in\cB(E)).
\]
\begin{enumerate}[label=(\alph*)]
\item $\|S'-\Gamma(S)\|<\varepsilon$.
\item For every family $(G_\kappa)_{\kappa\in\cK}$ in $\cJ(E)_1$ there is $q\in z^2\C[z]$ with $|q|_1\le C$, $q(S')\in\cJ(E')_1$ and $\bigl\|q(S')-\sum_\kappa I_\kappa G_\kappa I_\kappa^*\bigr\|<\varepsilon$.
\item Let $M\in\cL'$, let $(x_\kappa)_{\kappa\in\cK}$ be a family in $E$, and let $x=\sum_\kappa I_\kappa x_\kappa$ and $x'=\sum_\kappa I_\kappa x'_\kappa$, where $x'_\kappa$ is the orthogonal projection of $x_\kappa$ onto $E_\sigma[\varphi_\kappa(M)]$. Then
\[
\dist(x',E'_-[M])\le\varepsilon\|x\|\quad\text{and}\quad\dist(x-x',E'\ominus E'_+[M])\le\varepsilon\|x\| .
\]
\item Let $r\ge\varepsilon$, and let $v,w\in E$ be such that for every $M\in\cL'$
\[
\dist(\iota v,E'_-[M])\ge3r\quad\text{or}\quad\dist(\iota w,E'\ominus E'_+[M])\ge3r .
\]
Then for all $x,y\in E'$ with $\|x-\iota v\|,\|y-\iota w\|\le r$ and $\|x\|,\|y\|\le1/\varepsilon$ there is $G\in\cJ(E')_1$ with $\operatorname{Re}\ip{Gx}y\ge\mu$.
\item Let $D$ be an operator on $E'$ with $\|D\|\le1$ that commutes with $S'$ and with all elements of $\cJ(E')$. There are $b_0,b_1\in\C$ and $G\in\cJ(E')$ such that the operator $D'=b_0+b_1S'+G$ satisfies $\|D'\|\le1+\varepsilon$ and $\|Dx-D'x\|\le\varepsilon\|x\|$ for all $x$ in the sum of the ranges of the isometries $I_\kappa$.
\end{enumerate}
If $v_0,v_1,v_2\in\cL'$ satisfy $v_i\wedge v_j=\bot$ and $v_i\vee v_j=\top$ for $i\ne j$, then these objects can be chosen such that in addition the following holds with some $\varpi>0$.
\begin{enumerate}[label=(\alph*),resume]
\item Let $B$ be an operator on $E'$ with $\|B\|\le1$ and $|\ip{Bx}y|\le\varpi\|x\|\|y\|$ for all $x\in E'_-[v_i]$, $y\in E'\ominus E'_+[v_i]$ and $i=0,1,2$. Then there is an operator $W$ on $E$ with $WS=SW$ and $\|\iota^*B\iota x-Wx\|\le\varepsilon\|x\|$ for all $x\in E$.
\end{enumerate}
\end{proposition}

\begin{proof}
Up to a few details this is \cite[Proposition~4.6]{Tom26c}, for the sets denoted there by $\Sigma=\{0\}$ and $\Xi=\emptyset$ and with $\delta=\varepsilon$ and $\varrho=\varepsilon/2$; condition~(4.1) in \cite{Tom26c} is satisfied for this $\Sigma$, and the normal operator in \cite[Proposition~4.6(a)]{Tom26c}, which is denoted by $M$ there, is $0$, since its eigenvalues belong to $\Sigma$. There $E'$ is constructed from an array $Y$ over $\cL'$ that contains the orthogonal sum $E^{\cA}$ of copies of $E$, and from two isometries $j_1,j_2:Y\to E'$ with orthogonal ranges. We have $I_\kappa x=j_iy$ for $\kappa=(i,\alpha)$, where $y\in E^{\cA}$ has the component $x$ with the index $\alpha$, and all other components of $y$ are $0$. Let $j=2^{-1/2}(j_1+j_2)$, and let $\theta:E\to E^{\cA}$ be the isometry that maps $x$ to the vector all of whose components are $|\cA|^{-1/2}x$. So $\iota=j\theta$. We list the points in which the statements differ.

By the construction $E'$ is the orthogonal sum of two spaces that are different from $0$, and one of them contains the ranges of $j_1$ and $j_2$. So the ranges of the $I_\kappa$ do not span $E'$. Part~(e) is contained in \cite[Proposition~4.6(e)]{Tom26c}, because these ranges are contained in $j_1Y+j_2Y$.

(c) In \cite{Tom26c} this is stated for families whose elements are equal to each other. The proof there shows that $j_iY_-[M]\subseteq E'_-[M]$ and $j_i^*E'_+[M]\subseteq Y_+[M]$ for $i=1,2$; by the second inclusion $j_i(Y\ominus Y_+[M])\subseteq E'\ominus E'_+[M]$. We have $x=j_1y_1+j_2y_2$ with $y_i=(x_{(i,\alpha)})_\alpha\in E^{\cA}$. By \cite[Lemma~3.1(a)]{Tom26c}, applied to $y_1$ and $y_2$, both distances in~(c) are at most $\frac\varepsilon2(\|y_1\|+\|y_2\|)\le\varepsilon\|x\|$.

(d) We have $\sqrt2j_1^*\iota v=\theta v$. Since $jY_-[M]\subseteq E'_-[M]$, the distance of $\theta v$ from $Y_-[M]$ is at least $\dist(\iota v,E'_-[M])$. Moreover $\|\sqrt2j_1^*x-\theta v\|\le\sqrt2r$. So if $\dist(\iota v,E'_-[M])\ge3r$, then $\dist(\sqrt2j_1^*x,Y_-[M])\ge3r-\sqrt2r\ge\varepsilon$. In the same way $\dist(\iota w,E'\ominus E'_+[M])\ge3r$ implies $\dist(\sqrt2j_2^*y,Y\ominus Y_+[M])\ge\varepsilon$. Hence the pair $(x,y)$ satisfies the assumption of \cite[Proposition~4.6(d)]{Tom26c}, which gives~(d).

(f) We use the construction in the proof of \cite[Proposition~3.4]{Tom26c}, with the three elements $v_0,v_1,v_2$ instead of the sets considered there; in this case it is simpler. If $a\ne\bot$ in $\cL'$, then $a\le v_i$ for at most one $i$, and if $b\ne\top$, then $v_i\le b$ for at most one $i$. So for all $a\ne\bot$ and $b\ne\top$ there is $i(a,b)\in\{0,1,2\}$ with $a\not\le v_{i(a,b)}$ and $v_{i(a,b)}\not\le b$. Let $Y^{00}$ be the array of \cite[Lemma~3.1]{Tom26c}, let $V=E^{\cA}$, and let $V^\circ$ and the subspaces $F_1,\dots,F_4$ of $V\oplus V^\circ$ be as in \cite[Subsection~3.5]{Tom26c}. As in the proof of \cite[Proposition~3.4]{Tom26c} we start with $Y^0=Y^{00}\oplus V^\circ$ and apply \cite[Lemma~3.2]{Tom26c} successively to $F_1,\dots,F_4$, each time with the single map $f(a,b)=(v_{i(a,b)},v_{i(a,b)})$. This is possible, since only rows $a\ne\bot$ and columns $b\ne\top$ occur in an array. By the rest of that proof, which does not change, we obtain an array $Y$ that can be used in \cite[Proposition~4.6]{Tom26c}, and a number $\varpi>0$ with the following property. If $B_0$ is an operator on $Y$ with $\|B_0\|\le1$ and $|\ip{B_0x}y|\le\varpi\|x\|\|y\|$ for all $x\in Y_-[v_i]$, $y\in Y\ominus Y_+[v_i]$ and $i=0,1,2$, then there are operators $W_\alpha$ on $E$, $\alpha\in\cA$, that commute with $S$ such that the compression of $B_0$ to $E^{\cA}$ differs from the operator $(x_\alpha)\mapsto(W_\alpha x_\alpha)$ in norm by at most $\varepsilon$. If $B$ is as in~(f), then $B_0=j^*Bj$ has this property, because $jY_-[M]\subseteq E'_-[M]$ and $j(Y\ominus Y_+[M])\subseteq E'\ominus E'_+[M]$ for all $M$. Since $\iota=j\theta$, the operator $W=|\cA|^{-1}\sum_\alpha W_\alpha$ satisfies~(f).
\end{proof}

\section{The operator}\label{sec:operator}

Let $L$ be a finite lattice with at least two elements, and let $\tau$ be a tree. We use the notation of Section~\ref{sec:trees}. In this section we construct an operator $T$ on a Hilbert space $\HH$; in Section~\ref{sec:cont} it will be identified with an operator $T_\tau$ on $\ell^2$. The recursion follows \cite[Section~5]{Tom26c}, and the choice of the constants $c_n$ and $\beta_n$ goes back to \cite{YR26}.

\subsection{The recursion}\label{ss:recursion}
We construct levels $(E_n,S_n)$ over the lattices $\cL_n$, $n\ge0$. Let $E_0$ be the orthogonal sum of copies of $\C^3$, one for each element of $\Omega(\cL_0)$; these are the blocks. Let $S_0$ act on each of them as $\frac18$ times the forward shift. Suppose that $(E_n,S_n)$ is known. Let $c_n\ge1$ be a number with
\begin{equation}\label{eq:cn}
\sum_i\|\mathsf R_i\|+\sum_j\|\mathsf C_j\|\le c_n,\qquad|b_0|+|b_1|+\|G\|\le c_n\|b_0+b_1S_n+G\|
\end{equation}
on $E_n$ for all $b_0,b_1\in\C$ and $G\in\cJ(E_n)$. Such a number exists, because the operator $b_0+b_1S_n+G$ is $0$ only if $b_0=b_1=0$ and $G=0$. By compactness there is $\beta_n\in(0,1]$ with the following property.
\begin{equation}\label{eq:betan}
\begin{gathered}
\text{If }D\in\cB(E_n),\ \|D\|\le1,\ \|DS_n-S_nD\|\le\beta_n\\
\text{and }\|DG-GD\|\le\beta_n\text{ for all }G\in\cJ(E_n)_1,\\
\text{then there is }D_1\in\cB(E_n)\text{ with }\|D_1\|\le1\text{ and }\|D-D_1\|\le\tfrac1{n+1}\\
\text{that commutes with }S_n\text{ and with all elements of }\cJ(E_n).
\end{gathered}
\end{equation}
Let $\Lambda_n$ be the maximum of the numbers
\[
n+1,\quad c_n^2,\quad\beta_n^{-1},\quad\sup\bigl\{\|(S_n-\zeta)^{-1}\|:\zeta\in\C,\ |\zeta|\ge\tfrac1{n+1}\bigr\}
\]
and, if $n\ge1$, of the numbers $\Lambda_{n-1}$, $C_{n-1}/\varepsilon_{n-1}$, $(\mu_{n-1}\varepsilon_{n-1}^2)^{-1}$ and, if it is defined, $\varpi_{n-1}^{-2}$. The supremum is finite, since $S_n$ is nilpotent. We put
\begin{equation}\label{eq:epsn}
\varepsilon_n=2^{-n-6}\Lambda_n^{-1}
\end{equation}
and apply Proposition~\ref{prop:step} to $(E_n,S_n)$, $\cL'=\cL_{n+1}$, $\cA=\cA_{n+1}$, the maps $\varphi_\alpha$ of Subsection~\ref{ss:labels}, $\varepsilon=\varepsilon_n$ and the sign $\sigma=\sigma_n$, where $\sigma_n=-$ if $n$ is even and $\sigma_n=+$ if $n$ is odd. If $\mathsf B_{n+1}$ has three elements and all of them belong to $\tau$, we choose the objects such that also part~(f) of the proposition holds, where $v_0,v_1,v_2$ are the elements of the three sets $V_{n+1}(t)$, $t\in\mathsf B_{n+1}$, each of which has only one element. We obtain the level $(E_{n+1},S_{n+1})$, and the other objects are denoted as in the proposition with the additional index $n$: $\cK_n=\{1,2\}\times\cA_{n+1}$, $\iota_n$, $\Gamma_n$, $C_n$, $\mu_n$ and, in the last case, $\varpi_n$. For the isometries $I_\kappa:E_n\to E_{n+1}$ and the maps $\varphi_\kappa:\cL_{n+1}\to\cL_n$ the index $n$ is determined by $\kappa\in\cK_n$; we regard the sets $\cK_0,\cK_1,\dots$ as disjoint. Let $\gamma_n=\sum_{m\ge n}\varepsilon_m$. Since $\Lambda_n$ increases with $n$,
\begin{equation}\label{eq:gamma}
\gamma_n\le2^{-n-5}\Lambda_n^{-1}\qquad(n\ge0).
\end{equation}

\subsection{The limit}\label{ss:limit}
We regard $E_n$ as a subspace of $E_{n+1}$ by means of the isometry $\iota_n$. Let $\HH$ be the completion of $\bigcup_nE_n$, a separable infinite-dimensional Hilbert space, and let $P_n$ be the orthogonal projection of $\HH$ onto $E_n$. For $G\in\cB(E_n)$ we have $\Gamma_n(G)\iota_n=\iota_nG$. So the operators $\Gamma_{m-1}\cdots\Gamma_n(G)$ on $E_m$, $m\ge n$, define an operator $\hat G$ on $\HH$. The map $G\mapsto\hat G$ is an isometric homomorphism with $\widehat{G^*}=\hat G^*$, every $E_m$ with $m\ge n$ reduces $\hat G$, and $\hat G|_{E_m}$ is the orthogonal sum of copies of $G$ and of an operator $0$; in particular $\hat G|_{E_n}=G$. By Proposition~\ref{prop:step}(a)
\[
\|\hat S_{n+1}-\hat S_n\|=\|S_{n+1}-\Gamma_n(S_n)\|\le\varepsilon_n .
\]
Hence the limit
\begin{equation}\label{eq:T}
T=\lim_n\hat S_n\quad\text{exists in norm, and}\quad\|T-\hat S_n\|\le\gamma_n,\quad\|T\|\le1 .
\end{equation}

\begin{lemma}\label{lem:cert}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item If $q$ is a polynomial with $q(0)=0$ and $n\ge0$, then $\|\widehat{q(S_n)}-q(T)\|\le|q|_1\gamma_n$. If $n\ge1$ and $|q|_1\le C_{n-1}$, this is at most $\varepsilon_{n-1}$.
\item $T$ is quasinilpotent.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $q(0)=0$, we have $\widehat{q(S_n)}=q(\hat S_n)$, and the estimate follows from~\eqref{eq:price} and~\eqref{eq:T}. The second statement holds because $C_{n-1}\gamma_n\le C_{n-1}\Lambda_n^{-1}\le\varepsilon_{n-1}$.

(b) Let $\zeta\ne0$ and $\frac1{n+1}\le|\zeta|$. On each $E_m$, $m\ge n$, the operator $\hat S_n-\zeta$ is an orthogonal sum of copies of $S_n-\zeta$ and of $-\zeta$. So it is invertible, and the norm of its inverse is at most $\Lambda_n$. Since $\|T-\hat S_n\|\le\gamma_n<\Lambda_n^{-1}$, the operator $T-\zeta$ is invertible.
\end{proof}

\section{Paths and ancestors}\label{sec:paths}

\subsection{The copies of \texorpdfstring{$E_n$}{En}}
For $0\le n\le m$ let $\Path_{n,m}=\cK_n\times\dots\times\cK_{m-1}$, and let $\Path_n=\prod_{j\ge n}\cK_j$ with the product $\mathbf P$ of the uniform distributions on the sets $\cK_j$. The elements of these sets are called \emph{paths}. For $c=(\kappa_n,\kappa_{n+1},\dots)\in\Path_n$ and $m\ge n$ let
\[
J_{c,m}=I_{\kappa_{m-1}}\cdots I_{\kappa_n}:E_n\to E_m,\qquad\varphi_{c,m}=\varphi_{\kappa_n}\circ\dots\circ\varphi_{\kappa_{m-1}}:\cL_m\to\cL_n ;
\]
for $m=n$ these are the identity maps. Since they depend only on $(\kappa_n,\dots,\kappa_{m-1})$, we use the same notation for $c\in\Path_{n,m}$. The isometries $J_{c,m}$, $c\in\Path_{n,m}$, have pairwise orthogonal ranges, and by the definition of $\iota_n,\dots,\iota_{m-1}$ and of $\hat G$
\begin{equation}\label{eq:embed}
x=|\Path_{n,m}|^{-1/2}\sum_{c\in\Path_{n,m}}J_{c,m}x\quad(x\in E_n),\qquad\hat G|_{E_m}=\sum_{c\in\Path_{n,m}}J_{c,m}GJ_{c,m}^*\quad(G\in\cB(E_n)).
\end{equation}
For $u\in E_m$ and $c\in\Path_n$ let $(\mathsf L_nu)(c)=|\Path_{n,m}|^{1/2}J_{c,m}^*u\in E_n$. By~\eqref{eq:embed}, applied to the step from $m$ to $m+1$, this does not change if $u$ is regarded as an element of $E_{m+1}$. We have $\int\|(\mathsf L_nu)(c)\|^2\,d\mathbf P(c)=\sum_{c\in\Path_{n,m}}\|J_{c,m}^*u\|^2\le\|u\|^2$. Hence $\mathsf L_n$ extends to a contraction from $\HH$ to the space $L^2(\Path_n;E_n)$ of all square integrable functions on $\Path_n$ with values in $E_n$, whose norm is also denoted by $\|\cdot\|$. By~\eqref{eq:embed}
\begin{equation}\label{eq:mean}
\mathsf L_nu=u\ \text{ (a constant function) for }u\in E_n,\qquad\int\mathsf L_nu\,d\mathbf P=P_nu\ \text{ for }u\in\HH .
\end{equation}

\subsection{The projections of the labels}
For $M\in\cL_n$ let $p_n(M)$ be the orthogonal projection of $\HH$ onto the subspace $(E_n)_{\sigma_n}[M]$ of $E_n$. So $p_n(\bot)=0$, $p_n(\top)=P_n$, and $p_n(M)\le p_n(M')$ if $M\le M'$.

\begin{lemma}\label{lem:lattice}
Let $M,M'\in\cL_n$.
\begin{enumerate}[label=(\alph*)]
\item If $n$ is even, then $\|y-p_n(M\wedge M')y\|\le c_n(\|y-p_n(M)y\|+\|y-p_n(M')y\|)$ for $y\in E_n$.
\item If $n$ is odd, then $\|p_n(M\vee M')y\|\le c_n(\|p_n(M)y\|+\|p_n(M')y\|)$ for $y\in E_n$.
\item If $M\not\le M'$ and if $u$ belongs to the block of $E_n$ with the index $(M,M')$, then $p_n(M)u=u$ and $\|u-p_n(M')u\|\ge c_n^{-1}\|u\|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Now $\sigma_n=-$. If $i\le M\wedge M'$, then $\mathsf R_iy\in(E_n)_-[M\wedge M']$. If $i\not\le M\wedge M'$, then $i\not\le M$ or $i\not\le M'$. In the first case $\mathsf R_ip_n(M)y=0$ and $\|\mathsf R_iy\|\le\|\mathsf R_i\|\|y-p_n(M)y\|$, and the second case is similar. Since $y=\sum_i\mathsf R_iy$, the distance of $y$ from $(E_n)_-[M\wedge M']$ is at most the right-hand side.

(b) Now $\sigma_n=+$. Let $y'\in(E_n)_+[M\vee M']$. This space is the sum of the columns $j$ with $M\vee M'\not\le j$, that is, with $M\not\le j$ or $M'\not\le j$. In the first case $\mathsf C_jy'\in(E_n)_+[M]$ and $|\ip y{\mathsf C_jy'}|\le\|p_n(M)y\|\|\mathsf C_j\|\|y'\|$, and the second case is similar. Summation over $j$ gives $|\ip y{y'}|\le c_n(\|p_n(M)y\|+\|p_n(M')y\|)\|y'\|$.

(c) The block is contained in $(E_n)_-[M]\subseteq(E_n)_{\sigma_n}[M]$, so $p_n(M)u=u$. If $\sigma_n=-$, then $\mathsf R_Mp_n(M')u=0$, since $M\not\le M'$, and $u=\mathsf R_M(u-p_n(M')u)$. If $\sigma_n=+$, then $\mathsf C_{M'}p_n(M')u=0$, because the column $M'$ does not occur in $(E_n)_+[M']$, and $u=\mathsf C_{M'}(u-p_n(M')u)$. In both cases $\|u\|\le c_n\|u-p_n(M')u\|$.
\end{proof}

By the next lemma the projection that corresponds to a label $M$ at the time $m$ acts on the copy of $E_n$ with the path $c$ approximately like the projection that corresponds to $\varphi_{c,m}(M)$.

\begin{lemma}\label{lem:path}
Let $0\le n<m$, $M\in\cL_m$ and $u\in E_m$. Then
\[
\bigl\|\mathsf L_np_m(M)u-p_n(\varphi_{\cdot,m}(M))\mathsf L_nu\bigr\|\le2\gamma_n\|u\| .
\]
Here $p_n(\varphi_{\cdot,m}(M))\mathsf L_nu$ is the function $c\mapsto p_n(\varphi_{c,m}(M))(\mathsf L_nu)(c)$.
\end{lemma}

\begin{proof}
We show by induction on $m$ that for all $M\in\cL_m$ and all families $(x_c)$ in $E_n$
\begin{equation}\label{eq:pathstep}
\Bigl\|p_m(M)x-\sum_{c\in\Path_{n,m}}J_{c,m}\,p_n(\varphi_{c,m}(M))x_c\Bigr\|\le2\sum_{n\le j<m}\varepsilon_j\,\|x\|\qquad\text{for }x=\sum_{c\in\Path_{n,m}}J_{c,m}x_c .
\end{equation}
Let $m=n+1$, and let $x'$ be the vector in Proposition~\ref{prop:step}(c). Since $(E_m)_-[M]\subseteq(E_m)_+[M]$, the projection $p_m(M)$ satisfies $\|p_m(M)x'-x'\|\le\varepsilon_n\|x\|$ and $\|p_m(M)(x-x')\|\le\varepsilon_n\|x\|$. This is~\eqref{eq:pathstep}. Suppose that~\eqref{eq:pathstep} holds for $m$, and let $x=\sum_{\kappa\in\cK_m}I_\kappa y_\kappa$ with $y_\kappa=\sum_cJ_{c,m}x_{(c,\kappa)}$ and $M\in\cL_{m+1}$. By the first case, for $m$ instead of $n$, the vector $p_{m+1}(M)x$ differs from $\sum_\kappa I_\kappa p_m(\varphi_\kappa(M))y_\kappa$ in norm by at most $2\varepsilon_m\|x\|$. We apply the assumption to $y_\kappa$ and to the label $\varphi_\kappa(M)\in\cL_m$. Since $I_\kappa J_{c,m}=J_{(c,\kappa),m+1}$ and $\varphi_{c,m}\circ\varphi_\kappa=\varphi_{(c,\kappa),m+1}$, this gives~\eqref{eq:pathstep} for $m+1$.

Now let $R$ be the orthogonal projection of $E_m$ onto the sum of the ranges of the isometries $J_{c,m}$, and let $A=\sum_cJ_{c,m}\,p_n(\varphi_{c,m}(M))J_{c,m}^*$. By~\eqref{eq:pathstep} we have $\|p_m(M)R-A\|\le2\gamma_n$ on $E_m$, and by taking adjoints $\|Rp_m(M)-A\|\le2\gamma_n$. Since $J_{c,m}^*=J_{c,m}^*R$, the value of the function in the lemma at $c$ is $|\Path_{n,m}|^{1/2}J_{c,m}^*(Rp_m(M)-A)u$. So its norm is at most $\|(Rp_m(M)-A)u\|\le2\gamma_n\|u\|$.
\end{proof}

\subsection{Ancestors}
Let $n<m$, $t\in\tau\cap\mathsf D_m$ and $v\in V_m(t)$. If $c\in\Path_n$ is chosen at random, then by~\eqref{eq:unif} and~\eqref{eq:rr}
\begin{equation}\label{eq:anc}
\varphi_{c,m}(v)\ \text{ is uniformly distributed on }V_n(r_n(t)).
\end{equation}
Indeed, $\varphi_{\kappa_{m-1}}(v)$ is uniformly distributed on $V_{m-1}(r_{m-1}(t))$, then $\varphi_{\kappa_{m-2}}\varphi_{\kappa_{m-1}}(v)$ on $V_{m-2}(r_{m-2}(t))$, and so on. We regard $\varphi_{c,m}(v)$ as the ancestor of $v$ at the time $n$ along the path $c$. Different labels of a node that was born before the time $n$ have different ancestors at the time $n$ along every path: if $t\in\tau$, $n(t)<n<m$, and $v\ne v'$ are the two elements of $V_m(t)$, then
\begin{equation}\label{eq:coal}
\varphi_{c,m}(v)\ne\varphi_{c,m}(v')\qquad\text{for all }c\in\Path_n .
\end{equation}
Indeed, for $n\le j<m$ all maps in $\cA_{j+1}$ are injective on $V_{j+1}(t)$ and map this set into $V_j(t)$, by~\eqref{eq:maps}.

For $s\in\tau\cup[\tau]$ and $n\ge0$ let
\[
\Phi_n(s)=\frac1{|V_n(r_n(s))|}\sum_{v\in V_n(r_n(s))}p_n(v) .
\]
So $0\le\Phi_n(s)\le1$, and $\Phi_n(s)$ depends only on $r_n(s)$.

\begin{lemma}\label{lem:Phi}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item If $n<m$, $t\in\tau\cap\mathsf D_m$ and $v\in V_m(t)$, then $\|P_np_m(v)u-\Phi_n(t)u\|\le2\gamma_n\|u\|$ for $u\in E_n$.
\item For every $s\in\tau\cup[\tau]$ the operators $\Phi_n(s)$ converge strongly to an operator $\Phi(s)$ with $0\le\Phi(s)\le1$, and $\|P_n\Phi(s)u-\Phi_n(s)u\|\le2\gamma_n\|u\|$ for $n\ge0$ and $u\in E_n$.
\item Every sequence $(s_k)$ in $\tau\cup[\tau]$ has a subsequence for which there is $s\in\tau\cup[\tau]$ with the following property: for every $n$ we have $r_n(s_k)=r_n(s)$ for all large $k$. For such a subsequence $\Phi(s_k)\to\Phi(s)$ in the weak operator topology. If moreover $n_k\to\infty$, $s_k\in\tau\cap\mathsf D_{n_k}$ and $v_k\in V_{n_k}(s_k)$, then $p_{n_k}(v_k)\to\Phi(s)$ in the weak operator topology.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\mathsf L_nu=u$, Lemma~\ref{lem:path} says that the functions $\mathsf L_np_m(v)u$ and $c\mapsto p_n(\varphi_{c,m}(v))u$ differ in norm by at most $2\gamma_n\|u\|$. Their integrals are $P_np_m(v)u$ by~\eqref{eq:mean} and $\Phi_n(t)u$ by~\eqref{eq:anc}.

(b) Let $m>n$. We apply~(a) to $t=r_m(s)$ and to all $v\in V_m(t)$. Since $\Phi_n(r_m(s))=\Phi_n(s)$ by~\eqref{eq:rr}, we get $\|P_n\Phi_m(s)u-\Phi_n(s)u\|\le2\gamma_n\|u\|$ for $u\in E_n$. So for $u,w\in\bigcup_nE_n$ the numbers $\ip{\Phi_m(s)u}w$ form a Cauchy sequence. Therefore $\Phi_m(s)$ converges in the weak operator topology to an operator $\Phi(s)$ with $0\le\Phi(s)\le1$ and with the estimate in~(b). For $u\in E_l$ and $n\ge l$ we have $\|\Phi(s)u-\Phi_n(s)u\|\le\|(1-P_n)\Phi(s)u\|+2\gamma_n\|u\|$, and this tends to $0$ as $n\to\infty$.

(c) Since the sets $\mathsf D_n$ are finite, there is a subsequence such that for every $n$ the element $r_n(s_k)$ is the same, say $\rho_n$, for all large $k$. By~\eqref{eq:rr} $\rho_n=r_n(\rho_{n+1})\seg\rho_{n+1}$. Hence there is a finite or infinite sequence $s$ whose finite initial segments are the initial segments of the $\rho_n$, and $s\in\tau\cup[\tau]$. Let $n\ge0$. Clearly $\rho_n\seg r_n(s)$. Conversely $r_n(s)\seg\rho_l$ for some $l\ge n$, and for large $k$ the sequence $\rho_l$ is an initial segment of $s_k$. So $r_n(s)\seg r_n(s_k)=\rho_n$, and $r_n(s)=\rho_n$.

If $r_n(s_k)=r_n(s)$, then $\Phi_n(s_k)=\Phi_n(s)$. By~(b) $\|P_n(\Phi(s_k)-\Phi(s))u\|\le4\gamma_n\|u\|$ for $u\in E_n$ and all large $k$, and this gives the convergence of $\Phi(s_k)$, because $\gamma_n\to0$. The last statement follows in the same way from~(a) and~(b).
\end{proof}

\begin{lemma}\label{lem:wait}
Let $t\in\tau$ and $u\in\HH$. If $\Phi(t)u=u$, then $u=0$.
\end{lemma}

\begin{proof}
Let $\Phi(t)u=u$. For $m>n(t)$ let $v_m$ and $v'_m$ be the two elements of $V_m(t)$, and let $\omega_m$ be the larger one of the numbers $\|u-p_m(v_m)u\|$ and $\|u-p_m(v'_m)u\|$. We have $r_m(t)=t$, and hence by Lemma~\ref{lem:Phi}(b)
\[
\tfrac12\|u-p_m(v_m)u\|^2+\tfrac12\|u-p_m(v'_m)u\|^2=\|u\|^2-\ip{\Phi_m(t)u}u\longrightarrow0\qquad(m\to\infty).
\]
So $\omega_m\to0$. Let $n>n(t)$ be even and $m>n$. The vector $u_m=P_mu$ satisfies $\|u_m-p_m(v_m)u_m\|=\|P_m(u-p_m(v_m)u)\|\le\omega_m$. Hence Lemma~\ref{lem:path} gives
\begin{equation}\label{eq:near}
\bigl\|\mathsf L_nu_m-p_n(\varphi_{\cdot,m}(v_m))\mathsf L_nu_m\bigr\|\le\omega_m+2\gamma_n\|u\|,
\end{equation}
and the same holds for $v'_m$. By~\eqref{eq:coal} the labels $\varphi_{c,m}(v_m)$ and $\varphi_{c,m}(v'_m)$ are different elements of $V_n$ for every $c\in\Path_n$, and so their infimum in $\cL_n$ is $\bot$. Since $p_n(\bot)=0$, Lemma~\ref{lem:lattice}(a) and~\eqref{eq:near} give $\|\mathsf L_nu_m\|\le2c_n(\omega_m+2\gamma_n\|u\|)$. By~\eqref{eq:mean} $P_nu=P_nu_m$ is the integral of $\mathsf L_nu_m$, and therefore $\|P_nu\|\le2c_n(\omega_m+2\gamma_n\|u\|)$. For $m\to\infty$ we get $\|P_nu\|\le4c_n\gamma_n\|u\|$, and by~\eqref{eq:gamma} this is at most $2^{-n}\|u\|$. For $n\to\infty$, $n$ even, we get $u=0$.
\end{proof}

\section{The invariant subspaces}\label{sec:spaces}

\subsection{The subspaces \texorpdfstring{$\HH_z$}{Hz}}
Let $Z=L\sqcup[\tau]$. For $a\in L$ and $m\ge0$ let $v_m(a)=a$ and $\mathsf N(a)=\N$. For $x\in[\tau]$ and $m\in\mathsf N(x)$ the set $V_m(r_m(x))$ has exactly one element, and we denote it by $v_m(x)$. So $v_m(z)\in\cL_m$ is defined for $z\in Z$ and $m\in\mathsf N(z)$. For $n\ge0$ and $c\in\Path_n$ let
\[
a_n(z,c)=\varphi_{c,m}(v_m(z))\in\cL_n,\qquad m\in\mathsf N(z),\ m>n .
\]
This does not depend on $m$. For $z\in L$ it is clear, and $a_n(z,c)=z$. Let $z\in[\tau]$, and let $m<m'$ be elements of $\mathsf N(z)$ with $n<m$. Then $\varphi_{c,m'}=\varphi_{c,m}\circ\varphi_{\kappa_m}\circ\dots\circ\varphi_{\kappa_{m'-1}}$, and the last maps send $v_{m'}(z)$ to an element of $V_m(r_m(z))$, that is, to $v_m(z)$. We also see that $a_n(z,c)\in V_n(r_n(z))$ for $z\in[\tau]$, and that $a_n(z,c)=v_n(z)$ for all $c$ if $n\in\mathsf N(z)$.

\begin{proposition}\label{prop:Pz}
For $z\in Z$ the projections $p_m(v_m(z))$ converge strongly to an orthogonal projection $P_z$ as $m\to\infty$ in $\mathsf N(z)$. We have $P_\bot=0$, $P_\top=1$, $P_z=\Phi(z)$ for $z\in[\tau]$, and
\begin{equation}\label{eq:LP}
\bigl\|\mathsf L_nP_zu-p_n(a_n(z,\cdot))\mathsf L_nu\bigr\|\le2\gamma_n\|u\|\qquad(n\ge0,\ u\in\HH).
\end{equation}
In particular,
\begin{equation}\label{eq:PP}
\bigl\|P_nP_zu-p_n(v_n(z))u\bigr\|\le2\gamma_n\|u\|\qquad(n\in\mathsf N(z),\ u\in E_n).
\end{equation}
The range $\HH_z$ of $P_z$ belongs to $\Lat T$.
\end{proposition}

\begin{proof}
For $z\in[\tau]$ and $m\in\mathsf N(z)$ we have $\Phi_m(z)=p_m(v_m(z))$, and these projections converge strongly to $\Phi(z)$ by Lemma~\ref{lem:Phi}(b). For $z\in L$ Lemma~\ref{lem:path}, \eqref{eq:mean} and $\varphi_{c,m}(z)=z$ give $\|P_np_m(z)u-p_n(z)u\|\le2\gamma_n\|u\|$ for $n<m$ and $u\in E_n$, and as in the proof of Lemma~\ref{lem:Phi}(b) it follows that $p_m(z)$ converges strongly. A strong limit of orthogonal projections is an orthogonal projection. Clearly $P_\bot=0$ and $P_\top=1$. To prove~\eqref{eq:LP} we apply Lemma~\ref{lem:path} to $P_mu$ and $M=v_m(z)$ for $m\in\mathsf N(z)$, $m>n$, and let $m\to\infty$. For $n\in\mathsf N(z)$ and $u\in E_n$ we have $p_n(a_n(z,\cdot))\mathsf L_nu=p_n(v_n(z))u$, a constant function, and~\eqref{eq:PP} follows by integration.

Let $u\in\HH_z$ and $u_m=p_m(v_m(z))u$ for $m\in\mathsf N(z)$. Then $u_m\to u$. Since the blocks of $E_m$ are invariant under $S_m$, the vector $S_mu_m$ belongs to the range of $p_m(v_m(z))$. By~\eqref{eq:T} $S_mu_m=\hat S_mu_m\to Tu$. Hence $P_zTu=\lim_mp_m(v_m(z))S_mu_m=\lim_mS_mu_m=Tu$.
\end{proof}

\begin{proposition}\label{prop:lat}
Let $z,z'\in Z$.
\begin{enumerate}[label=(\alph*)]
\item $\HH_z\cap\HH_{z'}=\HH_{z\wedge z'}$, and $\HH_z+\HH_{z'}$ is a dense subspace of $\HH_{z\vee z'}$.
\item $z\le z'$ if and only if $\HH_z\subseteq\HH_{z'}$. If $z<z'$, then $\HH_{z'}\ominus\HH_z$ has infinite dimension.
\end{enumerate}
\end{proposition}

\begin{proof}
If $z\le z'$, then $\HH_z\subseteq\HH_{z'}$. This is clear if $z=z'$, $z=\bot$ or $z'=\top$, and otherwise $z,z'\in L$ and $p_m(z)\le p_m(z')$ for all $m$. So in~(a) the inclusions $\HH_{z\wedge z'}\subseteq\HH_z\cap\HH_{z'}$ and $\HH_z+\HH_{z'}\subseteq\HH_{z\vee z'}$ hold, and in the rest of the proof of~(a) we may assume that neither $z\le z'$ nor $z'\le z$. Then $e=z\wedge z'$ and $f=z\vee z'$ belong to $L$, and for all large $n$ and all $c\in\Path_n$
\[
a_n(z,c)\wedge a_n(z',c)=e,\qquad a_n(z,c)\vee a_n(z',c)=f\qquad\text{in }\cL_n .
\]
This is clear if $z,z'\in L$. Otherwise $e=\bot$, $f=\top$, and $a_n(z,c)$ and $a_n(z',c)$ are two elements of $\cL_n$ different from $\bot$ and $\top$, at least one of which belongs to $V_n$. They are different from each other; if $z,z'\in[\tau]$, this is true for all $n$ with $r_n(z)\ne r_n(z')$.

Let $u\in\HH_z\cap\HH_{z'}$, and let $n$ be even and large. By~\eqref{eq:LP} $\mathsf L_nu$ differs from $p_n(a_n(z,\cdot))\mathsf L_nu$ and from $p_n(a_n(z',\cdot))\mathsf L_nu$ in norm by at most $2\gamma_n\|u\|$. So by Lemma~\ref{lem:lattice}(a) $\|\mathsf L_nu-p_n(e)\mathsf L_nu\|\le4c_n\gamma_n\|u\|$. Integration gives $\|P_nu-p_n(e)P_nu\|\le4c_n\gamma_n\|u\|$, and this tends to $0$ by~\eqref{eq:gamma}. Hence $u=P_eu$.

Let $w$ be orthogonal to $\HH_z$ and $\HH_{z'}$, and let $n$ be odd and large. By~\eqref{eq:LP} the norms of $p_n(a_n(z,\cdot))\mathsf L_nw$ and $p_n(a_n(z',\cdot))\mathsf L_nw$ are at most $2\gamma_n\|w\|$. So by Lemma~\ref{lem:lattice}(b) and integration $\|p_n(f)P_nw\|\le4c_n\gamma_n\|w\|$. Hence $P_fw=0$. This proves~(a).

(b) Let $z<z'$. At most one of these elements belongs to $[\tau]$, so $\mathsf N(z)\cap\mathsf N(z')$ is infinite. Let $n$ be an element of this set, $v=v_n(z)$ and $v'=v_n(z')$. Then $v'\not\le v$. Let $u$ be a unit vector in the block of $E_n$ with the index $(v',v)$. By Lemma~\ref{lem:lattice}(c) $p_n(v')u=u$ and $\|p_n(v)u\|^2=1-\|u-p_n(v)u\|^2\le1-c_n^{-2}$. So~\eqref{eq:PP} gives
\[
\ip{P_{z'}u}u\ge1-2\gamma_n,\qquad\ip{P_zu}u\le1-c_n^{-2}+2\gamma_n .
\]
Since $4\gamma_n<c_n^{-2}$ by~\eqref{eq:gamma}, the projection $P_{z'}-P_z$ is injective on this block. The dimension of the blocks of $E_n$ tends to $\infty$ as $n\to\infty$. So $P_{z'}-P_z$ has infinite rank. Finally let $z\not\le z'$. Then $z\wedge z'<z$, and $\HH_z\cap\HH_{z'}=\HH_{z\wedge z'}\ne\HH_z$.
\end{proof}

\subsection{There are no other invariant subspaces}

\begin{proposition}\label{prop:pair}
Let $v,w\in\HH$. If $\ip{q(T)v}w=0$ for all polynomials $q$, then there is $z\in Z$ with $v\in\HH_z$ and $w\perp\HH_z$.
\end{proposition}

\begin{proof}
Suppose that there is no such $z$. Taking $z=\bot$ and $z=\top$ we see that $v\ne0$ and $w\ne0$. First we show that there are $\varepsilon\in(0,1]$ and $n_0$ such that for all $n\ge n_0$ and all $M\in\cL_n$
\begin{equation}\label{eq:pair}
\dist(v,(E_n)_-[M])\ge\varepsilon\quad\text{or}\quad\dist(w,E_n\ominus(E_n)_+[M])\ge\varepsilon .
\end{equation}
Otherwise there are $n_1<n_2<\cdots$ and $M_k\in\cL_{n_k}$ for which both distances tend to $0$. Since $(E_n)_-[M]\subseteq(E_n)_{\sigma_n}[M]\subseteq(E_n)_+[M]$, it follows that $p_{n_k}(M_k)v\to v$ and $p_{n_k}(M_k)w\to0$. We pass to a subsequence. If $M_k=a\in L$ for all $k$, then $P_av=v$ and $P_aw=0$, in contradiction to our assumption. So we may assume that $M_k\in V_{n_k}(s_k)$ with $s_k\in\tau\cap\mathsf D_{n_k}$, and by Lemma~\ref{lem:Phi}(c) that $p_{n_k}(M_k)\to\Phi(s)$ in the weak operator topology for some $s\in\tau\cup[\tau]$. Then $\ip{\Phi(s)v}v=\|v\|^2$ and $\ip{\Phi(s)w}w=0$. Since $0\le\Phi(s)\le1$, we get $\Phi(s)v=v$ and $\Phi(s)w=0$. If $s\in[\tau]$, then $v\in\HH_s$ and $w\perp\HH_s$, a contradiction. If $s\in\tau$, then $v=0$ by Lemma~\ref{lem:wait}, again a contradiction.

The rest of the proof is the argument of \cite{A5} and \cite{LG26} in the form of \cite[Proposition~7.1]{Tom26c}. Let $r=\varepsilon/4$. For vectors $x,y$ let $\|(x,y)\|^2=\|x\|^2+\|y\|^2$. Choose $n\ge n_0$ so large that $\varepsilon_n\le r$ and $\max(\|(v,w)\|,\|v\|+2r,\|w\|+2r)\le1/\varepsilon_n$, and that there are $v^\circ,w^\circ\in E_n$ with $\|v^\circ-v\|,\|w^\circ-w\|<r/4$. Put $\mu=\mu_n$ and $\lambda=\mu/r^2$.

\emph{Step 1. For all $x,y\in E_{n+1}$ there is $U\in\cJ(E_{n+1})_1$ with}
\[
\mu\le\operatorname{Re}\ip{Ux}y+\lambda\,\|(x-v^\circ,y-w^\circ)\|^2.
\]
If $\|(x-v^\circ,y-w^\circ)\|\ge r$, take $U=0$. Otherwise $\|x\|,\|y\|\le1/\varepsilon_n$. By~\eqref{eq:pair} for $n+1$ the vectors $v^\circ$ and $w^\circ$ satisfy the assumption in Proposition~\ref{prop:step}(d) for the step from $E_n$ to $E_{n+1}$, because $4r-r/4\ge3r$, and this proposition gives $U$.

\emph{Step 2. For all $m>n$ and $x,y\in E_m$ there is $U\in\cJ(E_m)_1$ with}
\begin{equation}\label{eq:prop}
\mu\le\operatorname{Re}\ip{Ux}y+\lambda\,\|(x-v^\circ,y-w^\circ)\|^2+\sum_{n<l<m}\varepsilon_l\,\|(x,y)\|^2,
\end{equation}
\emph{and for $m>n+1$ this $U$ can be chosen such that $\|\hat U-q(T)\|\le\varepsilon_{m-1}$ for some polynomial $q$.} For $m=n+1$ this is Step~1. Suppose that it holds for $m$, and let $x,y\in E_{m+1}$. For $\kappa\in\cK_m$ let $x_\kappa=|\cK_m|^{1/2}I_\kappa^*x$ and $y_\kappa=|\cK_m|^{1/2}I_\kappa^*y$, and let $U_\kappa\in\cJ(E_m)_1$ be the operator for the pair $(x_\kappa,y_\kappa)$. Take the mean of the inequalities~\eqref{eq:prop} for these pairs over $\kappa\in\cK_m$. The mean of $\ip{U_\kappa x_\kappa}{y_\kappa}$ is $\ip{\sum_\kappa I_\kappa U_\kappa I_\kappa^*x}y$. The mean of $\|(x_\kappa,y_\kappa)\|^2$ is at most $\|(x,y)\|^2$, and since $|\cK_m|^{1/2}I_\kappa^*v^\circ=v^\circ$ and $|\cK_m|^{1/2}I_\kappa^*w^\circ=w^\circ$, the mean of $\|(x_\kappa-v^\circ,y_\kappa-w^\circ)\|^2$ is at most $\|(x-v^\circ,y-w^\circ)\|^2$. Let $q$ be the polynomial in Proposition~\ref{prop:step}(b) for the family $(U_\kappa)$, and let $U=q(S_{m+1})\in\cJ(E_{m+1})_1$. If we replace $\sum_\kappa I_\kappa U_\kappa I_\kappa^*$ by $U$, the first term changes by at most $\varepsilon_m\|x\|\|y\|\le\varepsilon_m\|(x,y)\|^2$. This gives~\eqref{eq:prop} for $m+1$. Since $|q|_1\le C_m$, the last claim follows from Lemma~\ref{lem:cert}(a).

\emph{Step 3: conclusion.} For $m>n+1$ let $x_m=P_mv$ and $y_m=P_mw$, and let $U_m$ and $q_m$ be as in Step~2 for this pair. Since $\ip{q_m(T)v}w=0$, $\|\hat U_m\|\le1$ and $\hat U_m|_{E_m}=U_m$,
\[
|\ip{U_mx_m}{y_m}|\le\|x_m-v\|\|y_m\|+\|v\|\|y_m-w\|+\varepsilon_{m-1}\|v\|\|w\|\longrightarrow0 .
\]
By~\eqref{eq:gamma} and the choice of $\Lambda_{n+1}$ we have $\sum_{l>n}\varepsilon_l=\gamma_{n+1}\le\mu\varepsilon_n^2/4$. Passing to the limit in~\eqref{eq:prop} we get
\[
\mu\le\lambda\,\|(v-v^\circ,w-w^\circ)\|^2+\frac{\mu\varepsilon_n^2}4\,\|(v,w)\|^2\le\frac\mu{r^2}\cdot\frac{2r^2}{16}+\frac\mu4<\mu ,
\]
a contradiction.
\end{proof}

\begin{proposition}\label{prop:LatT}
The map $z\mapsto\HH_z$ is an isomorphism of the lattice $Z=L\sqcup[\tau]$ onto $\Lat T$. Its restriction to $[\tau]$ is a homeomorphism onto a closed subset of $\Lat T$ for the strong operator topology.
\end{proposition}

\begin{proof}
By Propositions~\ref{prop:Pz} and~\ref{prop:lat} it remains for the first statement to show that every $\mathcal M\in\Lat T$ is one of the spaces $\HH_z$. For $v\in\mathcal M$ let $Z_v=\{z\in Z:v\in\HH_z\}$. This set contains $\top$, and by Proposition~\ref{prop:lat}(a) it contains $z\wedge z'$ for all $z,z'\in Z_v$. In $Z$ there is no infinite strictly decreasing or increasing sequence. So $Z_v$ has a least element $a(v)$. Let $w\in\mathcal M^\perp$. Then $\ip{q(T)v}w=0$ for all polynomials $q$, and Proposition~\ref{prop:pair} gives $z\in Z_v$ with $w\perp\HH_z$. Since $\HH_{a(v)}\subseteq\HH_z$, $w$ is orthogonal to $\HH_{a(v)}$. Hence $\HH_{a(v)}\subseteq\mathcal M$. Among the finite suprema $a(v_1)\vee\dots\vee a(v_l)$ with $v_1,\dots,v_l\in\mathcal M$ there is a largest one, say $b$, and $a(v)\le b$ for all $v\in\mathcal M$. By Proposition~\ref{prop:lat}(a) $\HH_b$ is the closure of a sum of subspaces of $\mathcal M$, so $\HH_b\subseteq\mathcal M$. On the other hand $v\in\HH_{a(v)}\subseteq\HH_b$ for all $v\in\mathcal M$. So $\mathcal M=\HH_b$.

On the set of all orthogonal projections the weak and the strong operator topology agree. If $x_k\to x$ in $[\tau]$, then for every $n$ we have $r_n(x_k)=r_n(x)$ for all large $k$, and $P_{x_k}\to P_x$ by Lemma~\ref{lem:Phi}(c). Now let $x_k\in[\tau]$ and suppose that $P_{x_k}\to P_z$ for some $z\in Z$. We show that $z\in[\tau]$ and $x_k\to z$. It suffices to find a subsequence with $x_k\to z$. By Lemma~\ref{lem:Phi}(c) there are $s\in\tau\cup[\tau]$ and a subsequence with $r_n(x_k)=r_n(s)$ for all large $k$, for every $n$, and with $P_{x_k}=\Phi(x_k)\to\Phi(s)$; so $\Phi(s)=P_z$. If $s\in[\tau]$, then $z=s$ by Proposition~\ref{prop:lat}(b), and $x_k\to s$. Suppose that $s\in\tau$. Then the projection $\Phi(s)=P_z$ is $0$ by Lemma~\ref{lem:wait}. But for a unit vector $u$ in the block of $E_n$ with the index $(v,\bot)$, where $v\in V_n(r_n(s))$, we have $p_n(v)u=u$ and hence $\ip{\Phi_n(s)u}u\ge|V_n(r_n(s))|^{-1}\ge\frac12$. So Lemma~\ref{lem:Phi}(b) gives $\ip{\Phi(s)u}u\ge\frac12-2\gamma_n>0$, a contradiction.
\end{proof}

\section{The commutant and reflexivity}\label{sec:comm}

\begin{proposition}\label{prop:comm}
Let $B$ be an operator on $\HH$ that commutes with $T$. There are polynomials $q_n$ such that $q_n(T)\to B$ in the strong operator topology. In particular, every element of $\Lat T$ is hyperinvariant.
\end{proposition}

\begin{proof}
This is proved as in \cite[Section~8.1]{Tom26c}. Let $\|B\|\le1$, $n\ge1$ and $D=P_nB|_{E_n}$. For $G\in\cJ(E_n)_1$ we apply Proposition~\ref{prop:step}(b) to the constant family with the value $G$. We obtain $q\in z^2\C[z]$ with $|q|_1\le C_n$ and $\|q(S_{n+1})-\Gamma_n(G)\|\le\varepsilon_n$, and Lemma~\ref{lem:cert}(a) gives
\begin{equation}\label{eq:qG}
\|q(T)-\hat G\|\le2\varepsilon_n .
\end{equation}
The space $E_n$ reduces $\hat G$, and $\hat G|_{E_n}=G$. Since $B$ commutes with $q(T)$, we get
\[
\|DG-GD\|\le\|B(\hat G-q(T))-(\hat G-q(T))B\|\le4\varepsilon_n\le\beta_n .
\]
In the same way~\eqref{eq:T} gives $\|DS_n-S_nD\|\le2\gamma_n\le\beta_n$. Let $D_1$ be the operator in~\eqref{eq:betan}. By Proposition~\ref{prop:step}(e) for the step from $E_{n-1}$ to $E_n$ there is an operator $D'=b_0+b_1S_n+G$ with $G\in\cJ(E_n)$, $\|D'\|\le2$ and $\|D_1u-D'u\|\le\varepsilon_{n-1}\|u\|$ for $u\in E_{n-1}$. If $G\ne0$, let $q$ be the polynomial in~\eqref{eq:qG} for $G/\|G\|$; if $G=0$, let $q=0$. Put $q_n=b_0+b_1z+\|G\|q$. By~\eqref{eq:cn} $|b_1|+\|G\|\le2c_n$. So
\[
\|q_n(T)-(b_0+b_1\hat S_n+\hat G)\|\le|b_1|\gamma_n+2\|G\|\varepsilon_n\le4c_n(\gamma_n+\varepsilon_n)\le2^{-n}.
\]
On each $E_m$, $m\ge n$, the operator $b_0+b_1\hat S_n+\hat G$ is an orthogonal sum of copies of $D'$ and of $b_0$, and $|b_0|\le\|D'\|$, because $b_0$ is an eigenvalue of $D'$. So the norms $\|q_n(T)\|$ are at most $3$. If $u\in E_l$ and $n>l$, then $u\in E_{n-1}$ and
\[
\|q_n(T)u-Bu\|\le2^{-n}\|u\|+\|D'u-D_1u\|+\|D_1u-Du\|+\|(1-P_n)Bu\|\longrightarrow0\qquad(n\to\infty).
\]
Since $\bigcup_lE_l$ is dense in $\HH$, $q_n(T)\to B$ strongly.
\end{proof}

By Proposition~\ref{prop:comm} the commutant of $T$ is the algebra $\cW(T)$. The next proposition is proved as \cite[Theorem~8.4]{Tom26c}. The method is due to Yuan and Ren \cite{YR26}, who proved that for certain operators with a prescribed compact zero-dimensional space of nontrivial closed invariant subspaces any three of these subspaces determine $\cW(T)$ \cite[Theorem~8]{YR26}.

\begin{proposition}\label{prop:refl}
Let $s\in\N^\N$ be such that $x_i=(i)\cat s$ belongs to $[\tau]$ for $i=0,1,2$. Then $\Alg\{\HH_{x_0},\HH_{x_1},\HH_{x_2}\}=\cW(T)$, and $T$ is reflexive.
\end{proposition}

\begin{proof}
Let $B\in\Alg\{\HH_{x_0},\HH_{x_1},\HH_{x_2}\}$ and $\|B\|\le1$. We show that $B$ commutes with $T$. Then $B\in\cW(T)$ by Proposition~\ref{prop:comm}, and the proposition follows, because $\cW(T)\subseteq\Alg\Lat T\subseteq\Alg\{\HH_{x_0},\HH_{x_1},\HH_{x_2}\}$. For every $j\ge1$ the three initial segments of $x_0,x_1,x_2$ of length $j$ form one of the sets $\mathsf B_{n+1}$. So there are infinitely many $n$ such that $n+1\in\mathsf N(x_i)$ for $i=0,1,2$ and Proposition~\ref{prop:step}(f) was used in the step from $E_n$ to $E_{n+1}$, for the labels $v_i=v_{n+1}(x_i)$. Let $n$ be such a number, $m=n+1$ and $P=P_{x_i}$. For $x\in(E_m)_-[v_i]$ we have $p_m(v_i)x=x$, and for $y\in E_m\ominus(E_m)_+[v_i]$ we have $p_m(v_i)y=0$. So by~\eqref{eq:PP}
\[
\|x-Px\|^2=\|x\|^2-\ip{Px}x\le2\gamma_m\|x\|^2,\qquad\|Py\|^2=\ip{Py}y\le2\gamma_m\|y\|^2 .
\]
Since $BP=PBP$, it follows that
\[
|\ip{Bx}y|\le|\ip{B(x-Px)}y|+|\ip{BPx}{Py}|\le2(2\gamma_m)^{1/2}\|x\|\|y\|\le\varpi_n\|x\|\|y\| ,
\]
because $8\gamma_m\le\Lambda_m^{-1}\le\varpi_n^2$. Hence the compression of $B$ to $E_m$ satisfies the assumption in Proposition~\ref{prop:step}(f), and there is an operator $W_n$ on $E_n$ with $W_nS_n=S_nW_n$ and $\|P_nBu-W_nu\|\le\varepsilon_n\|u\|$ for $u\in E_n$.

Let $u\in E_l$. For all $n\ge l$ as above
\[
\|P_nBS_nu-S_nP_nBu\|\le\|P_nBS_nu-W_nS_nu\|+\|S_nW_nu-S_nP_nBu\|\le2\varepsilon_n\|u\| .
\]
By~\eqref{eq:T} $S_nu=\hat S_nu\to Tu$ and $S_nP_nBu=\hat S_nP_nBu\to TBu$. So $BTu=TBu$ for all $u$ in the dense subspace $\bigcup_lE_l$.
\end{proof}

\section{The dependence on the tree}\label{sec:cont}

We now identify the spaces $\HH=\HH_\tau$ of the previous sections with $\ell^2$ such that $T$ depends continuously on $\tau$. All choices in Section~\ref{sec:operator} that concern the levels up to $(E_n,S_n)$ can be made such that they depend only on $n$ and on the finite set $\tau\cap\mathsf D_n$. This includes the numbers $\varepsilon_0,\dots,\varepsilon_n$, the sets $\cK_0,\dots,\cK_{n-1}$ and the corresponding isometries $I_\kappa$. By~\eqref{eq:gamma} $\gamma_n\le2^{-n-5}$ for all trees.

\begin{lemma}\label{lem:model}
For every tree $\tau$ there is a unitary operator $U_\tau:\HH_\tau\to\ell^2(\N\times\N)$ such that for every $n$ the operator $U_\tau\hat S_nU_\tau^*$ depends only on $n$ and on $\tau\cap\mathsf D_n$.
\end{lemma}

\begin{proof}
Let $F_0=E_0$, and for $n\ge1$ let $F_n$ be the orthogonal complement in $E_n$ of the sum of the ranges of the isometries $I_\kappa:E_{n-1}\to E_n$, $\kappa\in\cK_{n-1}$. By Proposition~\ref{prop:step} $F_n\ne0$. By induction on $m$ the space $E_m$ is the orthogonal sum of the spaces $J_{c,m}F_n$ with $0\le n\le m$ and $c\in\Path_{n,m}$. Let $Q_n$ be the orthogonal projection of $E_n$ onto $F_n$, and for $u\in\HH$ let $u_n\in L^2(\Path_n;F_n)$ be the function $c\mapsto Q_n(\mathsf L_nu)(c)$. If $u=J_{c',m}f$ with $f\in F_k$, $k\le m$ and $c'\in\Path_{k,m}$, then $u_k(c)=|\Path_{k,m}|^{1/2}f$ if the first $m-k$ elements of $c$ form the path $c'$, and $u_k(c)=0$ for all other $c$; moreover $u_n=0$ for $n\ne k$, since the spaces $J_{c,m}F_n$ are orthogonal to each other and $\mathsf L_nu=u\in E_{n-1}$ for $n>m$. So $u\mapsto(u_n)$ maps $E_m$ isometrically onto the space of all sequences $(u_n)$ for which $u_n=0$ for $n>m$ and $u_n(c)$ depends only on the first $m-n$ elements of $c$ for $n\le m$. The union of these spaces over $m$ is dense in $\bigoplus_nL^2(\Path_n;F_n)$, and hence $u\mapsto(u_n)$ is a unitary operator from $\HH$ onto this space.

By~\eqref{eq:embed} $\hat S_n$ acts on the subspace of $\HH$ that corresponds to $\bigoplus_{k\le n}L^2(\Path_k;F_k)$ and vanishes on its orthogonal complement. For $k\le n$ we write $\Path_k=\Path_{k,n}\times\Path_n$. Then $L^2(\Path_k;F_k)=L^2(\Path_n;L^2(\Path_{k,n};F_k))$. The map $(f_k)\mapsto\sum_{k\le n}|\Path_{k,n}|^{-1/2}\sum_cJ_{c,n}f_k(c)$ is a unitary operator from $\bigoplus_{k\le n}L^2(\Path_{k,n};F_k)$ onto $E_n$. So the subspace above is identified with $L^2(\Path_n;E_n)$, and $\hat S_n$ acts on it as the pointwise multiplication by $S_n$.

Fix for each $j$ an enumeration of $\cK_j$ by the numbers $0,\dots,|\cK_j|-1$, which depends only on $\tau\cap\mathsf D_{j+1}$. Note that $|\cK_j|\ge2$. The map
\[
\Path_n\to[0,1],\qquad(\kappa_n,\kappa_{n+1},\dots)\mapsto\sum_{j\ge n}\frac{\kappa_j}{|\cK_n|\cdots|\cK_j|},
\]
transforms $\mathbf P$ into the Lebesgue measure, and it is injective outside of a set of measure $0$. So it defines a unitary operator from $L^2(\Path_n;F_n)$ onto $L^2([0,1];F_n)$. For $k\le n$ the decomposition $\Path_k=\Path_{k,n}\times\Path_n$ corresponds to the division of $[0,1]$ into $|\Path_{k,n}|$ intervals of the same length, each of which is mapped onto $[0,1]$ by an increasing affine function. Hence on $\bigoplus_nL^2([0,1];F_n)$ the operator that corresponds to $\hat S_n$ depends only on the spaces $F_k$, $k\le n$, on $S_n$ and on the isometries $J_{c,n}$, $c\in\Path_{k,n}$, $k\le n$, and it vanishes on the summands with the indices greater than $n$. Finally choose for every $d\ge1$ a unitary operator from $L^2([0,1];\C^d)$ onto $\ell^2(\N)$, and an orthonormal basis of $F_n$ that depends only on $n$ and $\tau\cap\mathsf D_n$. We obtain a unitary operator from $\bigoplus_nL^2([0,1];F_n)$ onto $\ell^2(\N\times\N)$, and this proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
We identify $\ell^2(\N\times\N)$ with $\ell^2$ and put $T_\tau=U_\tau TU_\tau^*$. If $\tau$ and $\tau'$ are trees with $\tau\cap\mathsf D_n=\tau'\cap\mathsf D_n$, then by Lemma~\ref{lem:model} and~\eqref{eq:T} $\|T_\tau-T_{\tau'}\|\le2\cdot2^{-n-5}=2^{-n-4}$. Since the sets $\mathsf D_n$ are finite and their union is the set of all finite sequences, $\tau\mapsto T_\tau$ is continuous for the operator norm. By~\eqref{eq:T} and Lemma~\ref{lem:cert}(b) $T_\tau$ is a quasinilpotent contraction. The other statements are Propositions~\ref{prop:LatT}, \ref{prop:lat}(b), \ref{prop:comm} and~\ref{prop:refl}, transferred to $\ell^2$ by means of $U_\tau$.
\end{proof}

\section{Borel sets of operators}\label{sec:borel}

In this section we prove Theorems~\ref{thm:A} and~\ref{thm:C}, Corollary~\ref{cor:B} and Proposition~\ref{prop:borel}. For $R>0$ let $\cB_R$ be the closed ball with center $0$ and radius $R$ in $\cB(\ell^2)$. With the strong operator topology, and also with the strong$^*$ topology, $\cB_R$ is a Polish space, and with the weak operator topology it is compact and metrizable. By a theorem of Lusin and Souslin a continuous bijective map between Polish spaces is a Borel isomorphism. So the three topologies have the same Borel sets on $\cB_R$. The set $\cP$ of all orthogonal projections on $\ell^2$ with the strong operator topology is a Polish space; let $\mathsf d$ be a complete metric on $\cP$ that defines this topology. We write $P\wedge Q$ and $P\vee Q$ for the projections onto the intersection and onto the closure of the sum of the ranges of $P$ and $Q$. The maps $(P,Q)\mapsto P\wedge Q=\lim_k(PQP)^k$ and $(P,Q)\mapsto P\vee Q=1-(1-P)\wedge(1-Q)$ are Borel maps, and $\{(P,Q):P\le Q\}$ is closed. For $T\in\cB(\ell^2)$ we regard $\Lat T$ as a closed subset of $\cP$. The set $\{(T,P):P\in\Lat T\}=\{(T,P):TP=PTP\}$ is closed in $\cB_R\times\cP$ for the strong operator topology.

\subsection{Upper bounds}

\begin{lemma}\label{lem:hyper}
The set of all $(T,P)\in\cB_R\times\cP$ for which the range of $P$ is hyperinvariant for $T$ is a Borel set.
\end{lemma}

\begin{proof}
Let $\cB_R$ carry the strong$^*$ topology, $\cP$ the strong operator topology and $\cB_1$ the weak operator topology. If $T_k\to T$, $P_k\to P$ and $S_k\to S$ in these spaces, then for $x,y\in\ell^2$ the numbers $\ip{S_kT_kx}y$, $\ip{T_kS_kx}y=\ip{S_kx}{T_k^*y}$ and $\ip{(1-P_k)S_kP_kx}y=\ip{S_kP_kx}{(1-P_k)y}$ converge to $\ip{STx}y$, $\ip{TSx}y$ and $\ip{(1-P)SPx}y$. Hence for all $x,y$ and $\varepsilon>0$ the set of all $(T,P,S)\in\cB_R\times\cP\times\cB_1$ with $ST=TS$ and $|\ip{(1-P)SPx}y|\ge\varepsilon$ is closed. Since $\cB_1$ is compact, its projection to $\cB_R\times\cP$ is closed. The complement of the set in the lemma is the union of these projections for all $x,y$ in a countable dense subset of $\ell^2$ and all $\varepsilon=1/j$, $j\ge1$. So it is an $F_\sigma$ set.
\end{proof}

\begin{lemma}\label{lem:upper}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item The set of all $T\in\cB(\ell^2)$ that have a nontrivial closed invariant subspace and the set of all $T$ that have a nontrivial hyperinvariant subspace are analytic.
\item The set of all $T\in\cB(\ell^2)$ for which $\Lat T$ is totally ordered (finite, countable, compact, distributive, modular) is coanalytic. For every finite lattice $L$ the set of all $T$ for which $\Lat T$ is isomorphic to $L$ is coanalytic.
\end{enumerate}
\end{lemma}

\begin{proof}
It suffices to consider $T\in\cB_R$ for each integer $R\ge1$. Projections of Borel sets along Polish spaces are analytic. So~(a) follows from Lemma~\ref{lem:hyper} and the remarks before it.

(b) We show that the complements are analytic. The lattice $\Lat T$ is not totally ordered if and only if there are $P,Q\in\Lat T$ with $P\not\le Q$ and $Q\not\le P$. It is not distributive if and only if there are $P,Q,Q'\in\Lat T$ with $P\wedge(Q\vee Q')\ne(P\wedge Q)\vee(P\wedge Q')$, and it is not modular if and only if there are $P,Q,Q'\in\Lat T$ with $P\le Q'$ and $P\vee(Q\wedge Q')\ne(P\vee Q)\wedge Q'$. It is infinite if and only if there is a sequence of pairwise different elements of $\Lat T$. The closed set $\Lat T$ is uncountable if and only if there is a sequence $(P_k)$ in $\Lat T$ such that for every $k$ and every $j\ge1$ there is $l$ with $0<\mathsf d(P_k,P_l)<1/j$. Indeed, an uncountable closed subset of a Polish space contains a nonempty closed set without isolated points and a dense sequence of this set; conversely, the closure of $\{P_k:k\ge1\}$ is then a nonempty closed set without isolated points, and such a set is uncountable. Finally $\Lat T$, as a closed subset of a complete metric space, is not compact if and only if there are $j\ge1$ and a sequence $(P_k)$ in $\Lat T$ with $\mathsf d(P_k,P_l)\ge1/j$ for $k\ne l$. All these conditions describe projections of Borel sets.

Let $L$ be a finite lattice with $l$ elements. Choose a Borel isomorphism of $\cP$ onto a Borel subset of $\R$, and let $\prec$ be the corresponding linear order on $\cP$. Consider the Borel set of all $(T,P_1,\dots,P_l)$ such that $P_1\prec\dots\prec P_l$ are elements of $\Lat T$ and the set $\{P_1,\dots,P_l\}$ with the order $\le$ is isomorphic to $L$. By a theorem of Lusin the set of all $T$ for which there is exactly one such $(P_1,\dots,P_l)$ is coanalytic. The set of all $T$ for which $\Lat T$ has at most $l$ elements is also coanalytic. The lattice $\Lat T$ is isomorphic to $L$ if and only if $T$ belongs to both sets.
\end{proof}

\subsection{Reductions}\label{ss:reduction}
Let $\pi:\N\to\N$ be a map for which all sets $\pi^{-1}(i)$, $i\in\N$, are infinite. For a tree $\tau$ let $\tau^+$ be the tree that consists of $\emptyset$ and of all sequences $(i)\cat(t_1,\dots,t_l)$ with $i\in\N$, $l\ge0$ and $(\pi(t_1),\dots,\pi(t_l))\in\tau$. The map $\tau\mapsto\tau^+$ from $\Tr$ to $\Tr$ is continuous, and $[\tau^+]$ is the set of all $(i)\cat x$ with $i\in\N$ and $x=(t_1,t_2,\dots)\in\N^\N$ such that $(\pi(t_1),\pi(t_2),\dots)\in[\tau]$. So $[\tau^+]=\emptyset$ if $[\tau]=\emptyset$. If $[\tau]\ne\emptyset$, then $[\tau^+]$ is uncountable, it is not compact, and with $(0)\cat x$ it contains $(1)\cat x$ and $(2)\cat x$.

\begin{proposition}\label{prop:red}
Let $A$ be an analytic subset of a zero-dimensional Polish space $Y$, and let $L$ be a finite lattice with at least two elements. There is a map $f:Y\to\cB(\ell^2)$, continuous for the operator norm, whose values are quasinilpotent contractions, such that the following holds.
\begin{enumerate}[label=(\alph*)]
\item If $y\notin A$, then $\Lat f(y)$ is isomorphic to $L$.
\item If $y\in A$, then $\Lat f(y)$ is isomorphic to $L\sqcup S$ with an uncountable set $S$, it is not compact for the strong operator topology, and $f(y)$ is reflexive.
\end{enumerate}
In both cases all elements of $\Lat f(y)$ are hyperinvariant for $f(y)$.
\end{proposition}

\begin{proof}
There is a continuous map $g:Y\to\Tr$ such that $A$ is the set of all $y\in Y$ for which $g(y)$ has an infinite branch. This is well known. We may assume that $Y$ is a closed subset of $\N^\N$, and that $A\ne\emptyset$, since otherwise we can take $g(y)=\{\emptyset\}$. Then $A$ is the projection of a closed subset $F$ of $Y\times\N^\N$, and $g(y)$ is the set of all finite sequences $t$, of any length $l$, for which there is $(y',x)\in F$ such that $y'$ and $y$ have the same initial segment of length $l$ and $t$ is the initial segment of $x$ of length $l$. Put $f(y)=T_{g(y)^+}$ with the map of Theorem~\ref{thm:D} for the lattice $L$. All statements follow from Theorem~\ref{thm:D}. In case~(b) $\Lat f(y)$ is not compact, because it contains a closed subset that is homeomorphic to $[g(y)^+]$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
By Lemma~\ref{lem:upper}(a) the first two sets are analytic, and the set of all quasinilpotent operators is a Borel set, because $T\mapsto\|T^k\|$ is a Borel function for every $k$. Let $A$ and $Y$ be as in the definition of a complete analytic set, and let $f$ be the map of Proposition~\ref{prop:red} for the lattice $L=\{\bot,\top\}$. If $y\in A$, then $f(y)$ has a nontrivial hyperinvariant subspace, and if $y\notin A$, then $f(y)$ is transitive. So the four sets are complete analytic. If one of them were a Borel set for the norm topology, then its inverse image under $f$ would be a Borel set for every $A$, because $f$ is continuous for the norm topology. But there are analytic subsets of $\N^\N$ that are not Borel sets.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:B}]
(a) Let $f$ be such a map. By a theorem of Kuratowski it can be extended to a Borel map from $\cB(\ell^2)$ to $\cP$. Then $\cN$ is the set of all $T$ for which $f(T)$ is an element of $\Lat T$ different from $0$ and $1$, and this is a Borel set, in contradiction to Theorem~\ref{thm:A}.

(b) The union of the sets $\cN_k$ is coanalytic. If it contained all quasinilpotent elements of $\cN$, then the set of these elements would be the intersection of this union with the set of all quasinilpotent operators, and hence coanalytic. This contradicts Theorem~\ref{thm:A}, because a complete analytic set is not coanalytic.

(c) The set of all $T\in\cB(\ell^2)$ for which there are $S\in\cX$ and $V,V'\in\cB(\ell^2)$ with $VV'=V'V=1$ and $TV=VS$ is analytic, and it consists of transitive operators. If it contained all quasinilpotent transitive operators, then the set of these operators would be analytic, and its complement in the set of all quasinilpotent operators would be coanalytic, in contradiction to Theorem~\ref{thm:A}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
By Lemma~\ref{lem:upper}(b) the sets in~(a) and~(b) are coanalytic. Let $A$ be an analytic subset of a zero-dimensional Polish space $Y$.

(a) Let $f$ be the map of Proposition~\ref{prop:red} for the given lattice $L$. Then $\Lat f(y)$ is isomorphic to $L$ if and only if $y\notin A$, because $L$ is finite.

(b) Let $f$ be the map of Proposition~\ref{prop:red} for the lattice $L=\{\bot,a,b,\top\}$ with $\bot<a<b<\top$. If $y\notin A$, then $\Lat f(y)$ is totally ordered and finite, and so it has all the properties in~(b). If $y\in A$, then $\Lat f(y)$ is uncountable and not compact, and it contains an element $x$ that is not comparable with $a$ and $b$ such that $x\wedge b=\bot$ and $x\vee a=\top$. So $\Lat f(y)$ is not totally ordered, and it is not modular, because $a\vee(x\wedge b)=a$ and $(a\vee x)\wedge b=b$. Every distributive lattice is modular. So $\Lat f(y)$ has none of the properties in~(b).

(c) Let $f$ be the map of Proposition~\ref{prop:red} for $L=\{\bot,\top\}$. If $y\in A$, then $f(y)$ is reflexive. If $y\notin A$, then $f(y)$ is transitive and $\Alg\Lat f(y)=\cB(\ell^2)$. This algebra is not commutative, but $\cW(f(y))$ is commutative. So $f(y)$ is not reflexive. If the set of all reflexive operators were coanalytic, then its inverse image $A$ would be coanalytic, for every analytic set $A$, and this is not true.
\end{proof}

\subsection{Borel sets}

\begin{proof}[Proof of Proposition~\ref{prop:borel}]
(a) Let $\cB_R$ carry the strong$^*$ topology, and let $\mathsf U$ be the closed unit ball of $\ell^2$ with the weak topology, which is compact and metrizable. As in the proof of Lemma~\ref{lem:hyper} we see that the set of all $(T,\lambda,x)\in\cB_R\times\C\times\mathsf U$ with $|\lambda|\le R$, $Tx=\lambda x$ and $|\ip x{e_i}|\ge1/j$ is closed for all $i$ and $j$. So its projection to $\cB_R$ is closed, and the set of all $T\in\cB_R$ with an eigenvector is an $F_\sigma$ set. An operator $T$ has a nontrivial reducing subspace if and only if the von Neumann algebra of all operators that commute with $T$ and $T^*$ contains an operator that is not a multiple of $1$. The set of all $(T,S)\in\cB_R\times\cB_1$ such that $S$ commutes with $T$ and $T^*$ is closed if $\cB_1$ carries the weak operator topology, and the set of all $S\in\cB_1$ that are not multiples of $1$ is open and hence a countable union of closed sets. So the second set in~(a) is also an $F_\sigma$ set in $\cB_R$.

(b) An operator $T$ is compact if and only if $\|T(1-R_k)\|\to0$ for the orthogonal projections $R_k$ onto the span of $e_1,\dots,e_k$. So the nonzero compact operators form a Borel set $\mathcal F$. For $T\in\mathcal F$ let $F_T$ be the set of all $(x,y)\in\mathsf U\times\mathsf U$ with $Tx\ne0$, $y\ne0$ and $\ip{T^kx}y=0$ for all $k\ge1$. The set $\{(T,x,y):T\in\mathcal F,\ (x,y)\in F_T\}$ is a Borel set. For fixed $T$ and $k\ge1$ the operator $T^k$ is compact, so the maps $(x,y)\mapsto\ip{T^kx}y$ and $x\mapsto\|Tx\|$ are continuous on $\mathsf U\times\mathsf U$ and on $\mathsf U$. Hence $F_T$ is $\sigma$-compact. We show that $F_T$ is not empty. It suffices to find a nontrivial $\mathcal M\in\Lat T$ and $x\in\mathsf U$ with $Tx\ne0$ and $T^kx\in\mathcal M$ for all $k\ge1$, because then $(x,y)\in F_T$ for every $y\in\mathsf U\setminus\{0\}$ with $y\perp\mathcal M$. If the range of $T$ is not dense, let $\mathcal M$ be its closure, and let $x$ be any vector with $Tx\ne0$. If the range of $T$ is dense and $\ker T=0$, then by the theorem of Aronszajn and Smith \cite{AS54} there is a nontrivial $\mathcal M\in\Lat T$, and we take $x\in\mathcal M\setminus\{0\}$. Finally let the range of $T$ be dense and $\ker T\ne0$. Then $\ell^2/\ker T$ has infinite dimension, and by \cite{AS54} the compact operator that $T$ induces on this space has a nontrivial closed invariant subspace. Its inverse image $\mathcal M$ in $\ell^2$ is a nontrivial element of $\Lat T$ that is not contained in $\ker T$, and we take $x\in\mathcal M\setminus\ker T$.

By a theorem of Arsenin and Kunugui a Borel set whose sections are nonempty and $\sigma$-compact has a Borel uniformization. So there is a Borel map $T\mapsto(x_T,y_T)$ on $\mathcal F$ with $(x_T,y_T)\in F_T$. Let $f(T)$ be the orthogonal projection onto the closed linear span of the vectors $T^kx_T$, $k\ge1$. It depends on $T$ in a Borel way, for instance by the orthonormalization of this sequence. The range of $f(T)$ is invariant under $T$, it contains $Tx_T\ne0$, and it is orthogonal to $y_T\ne0$.
\end{proof}

\section{Other Banach spaces}\label{sec:banach}

In this section we prove Theorem~\ref{thm:X}. For a separable Banach space $X$ the closed balls of the space $\cB(X)$ of all bounded operators on $X$ are Polish spaces for the strong operator topology, and Borel, analytic and coanalytic subsets of $\cB(X)$ are defined as for $X=\ell^2$. We use the factorization method of Marshall \cite{Mar26}, who obtained transitive operators on the spaces $X$ in Theorem~\ref{thm:X} from transitive operators on $\ell^2$. We need it for operators that may have nontrivial closed invariant subspaces, and we need that the factorization depends on the operator in a Borel way. For transitive operators the next lemma is contained in \cite{Mar26}.

\begin{lemma}\label{lem:FG}
Let $X$ and $Y$ be Banach spaces, and let $F:X\to Y$ and $G:Y\to X$ be bounded injective operators with dense range. Then $GF$ has a nontrivial closed invariant subspace if and only if $FG$ has one, and the same is true for nontrivial hyperinvariant subspaces.
\end{lemma}

\begin{proof}
By symmetry it suffices to prove one direction. Let $M$ be a nontrivial closed subspace of $X$ that is invariant under $GF$, and let $N$ be the closure of $FM$. Then $N\ne0$, and $N$ is invariant under $FG$, because $FGFM\subseteq FM$. If $N=Y$, then $GY\subseteq\overline{GFM}\subseteq M$ and hence $M=X$, a contradiction. Now let $M$ be hyperinvariant for $GF$, and let $N$ be the closed linear span of all subspaces $AFM$, where $A$ commutes with $FG$. Then $N\supseteq FM\ne0$, and $N$ is hyperinvariant for $FG$. If $A$ commutes with $FG$, then $GAF$ commutes with $GF$, since $GAFGF=GFGAF$. So $GAFM\subseteq M$ for all these $A$. Hence $GN\subseteq M$, and again $N\ne Y$.
\end{proof}

\begin{proposition}[Marshall \cite{Mar26}]\label{prop:factor}
Let $T$ be an injective quasinilpotent operator with dense range on $\ell^2$, and let $W$ be an infinite-dimensional separable Banach space. There are injective operators $F:\ell^2\oplus W\to\ell^2$ and $G:\ell^2\to\ell^2\oplus W$ with dense range such that $FG=T$.
\end{proposition}

\begin{proof}
In \cite{Mar26} this is stated for transitive operators. We repeat the proof, because we shall need the construction.

Let $U$ be a closed subspace of $\ell^2$ of finite codimension and $\varepsilon>0$. There is a unit vector $k\in U$ with $\|T^*k\|<\varepsilon$. Otherwise $T^*$ would be bounded below on $U$, and since $U$ has finite codimension, the range of $T^*$ would be closed. Since $T^*$ is injective and has a dense range, it would be invertible, but it is quasinilpotent.

By a theorem of Markushevich, see \cite{LT77}, there are $w_j\in W$ and $f_j\in W^*$, $j\ge1$, with $f_i(w_j)=\delta_{ij}$ such that the span of the vectors $w_j$ is dense in $W$ and $\bigcap_j\ker f_j=0$. We may assume that $\|w_j\|=1$. Let $\eta_j=2^{-j}/(1+\|f_j\|)$. The subspace $T\ell^2$ is dense in $\ell^2$, and hence its intersection with every closed subspace $U$ of finite codimension is dense in $U$. So we can choose successively orthonormal vectors $k_1,k'_1,k_2,k'_2,\dots$ in $T\ell^2$ such that
\begin{equation}\label{eq:kj}
\|T^*k_j\|\le2^{-j}\eta_j\qquad(j\ge1).
\end{equation}
Let $K_2$ be the closed linear span of $k_1,k_2,\dots$ and $K_1=K_2^\perp$. Since $K_1$ contains the vectors $k'_j$, it has infinite dimension, and we can replace $\ell^2\oplus W$ by $K_1\oplus W$. Let
\begin{align*}
F(a,w)&=a+\sum_j\eta_jf_j(w)k_j&&(a\in K_1,\ w\in W),\\
Gy&=\Bigl(P_{K_1}Ty,\ \sum_j\eta_j^{-1}\ip{Ty}{k_j}w_j\Bigr)&&(y\in\ell^2),
\end{align*}
where $P_{K_1}$ is the orthogonal projection onto $K_1$. The first series converges, since $\eta_j\|f_j\|\le2^{-j}$, and the second one, since $\eta_j^{-1}|\ip y{T^*k_j}|\le2^{-j}\|y\|$. We have $FGy=P_{K_1}Ty+\sum_j\ip{Ty}{k_j}k_j=Ty$. If $F(a,w)=0$, then $a=0$ and $f_j(w)=0$ for all $j$, so $w=0$. The range of $F$ contains $K_1$ and the vectors $F(0,w_j)=\eta_jk_j$, so it is dense. The operator $G$ is injective, because $T=FG$ is injective.

To see that the range of $G$ is dense, let $b\in K_1$ and $\psi\in W^*$ be such that $\ip{P_{K_1}Ty}b+\sum_j\eta_j^{-1}\ip{Ty}{k_j}\psi(w_j)=0$ for all $y\in\ell^2$. For a vector $y$ with $Ty=k_m$ this equation says that $\eta_m^{-1}\psi(w_m)=0$. So $\psi(w_m)=0$ for all $m$ and $\psi=0$. Then $\ip{Ty}b=\ip{P_{K_1}Ty}b=0$ for all $y\in\ell^2$, and $b=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:X}]
We may assume that $X=\ell^2\oplus W$ with a separable Banach space $W$. If $W$ has finite dimension, then $X$ is isomorphic to $\ell^2$, and the assertion follows from Theorem~\ref{thm:A}. Let $W$ be infinite-dimensional. The closed subspaces of $X$ form a standard Borel space with the Effros Borel structure, and there are Borel maps $M\mapsto d_j(M)$, $j\ge1$, such that $\{d_j(M):j\ge1\}$ is a dense subset of $M$ for every closed subspace $M$. So the set of all pairs $(T,M)$ with $TM\subseteq M$ is a Borel set, and the operators on $X$ with a nontrivial closed invariant subspace form an analytic set.

Let $L=\{\bot,\top\}$, and for $\tau\in\Tr$ let $T_\tau$ be the operator of Theorem~\ref{thm:D}. It is quasinilpotent. It is injective and has a dense range, because otherwise there would be a closed invariant subspace of dimension $1$ or of codimension $1$, in contradiction to Theorem~\ref{thm:D}(a). Let $F_\tau$ and $G_\tau$ be the operators of Proposition~\ref{prop:factor} for $T=T_\tau$, where $K_1$ is identified with $\ell^2$ by means of an orthonormal basis, and let $f(\tau)=G_\tau F_\tau$. In the proof of the proposition the vectors $k_j$ and $k'_j$ can be chosen such that they depend on $\tau$ in a Borel way. To see this, fix an enumeration of a countable dense subset of $\ell^2$, and for $k_j$ take the first element $q$ of it such that the orthogonal projection of $Tq$ onto the orthogonal complement of the vectors chosen before is different from $0$ and gives, after normalization, a vector with~\eqref{eq:kj}. The vectors $k'_j$ are chosen in the same way, but without the condition~\eqref{eq:kj}. An orthonormal basis of $K_1$ is obtained from the projections of the standard basis vectors onto $K_1$ by orthonormalization. For the norm $\|a\|+\|w\|$ on $\ell^2\oplus W$ we have $\|F_\tau\|\le1$ and $\|G_\tau\|\le2$, and for every $x\in X$ the vector $G_\tau F_\tau x$ depends on $\tau$ in a Borel way. So $f$ is a Borel map from $\Tr$ to a closed ball in $\cB(X)$. The operators $f(\tau)$ are quasinilpotent, since $(G_\tau F_\tau)^{l+1}=G_\tau T_\tau^lF_\tau$ for $l\ge0$. By Lemma~\ref{lem:FG} and Theorem~\ref{thm:D} $f(\tau)$ has a nontrivial closed invariant subspace if and only if $\tau$ has an infinite branch, and the same is true for hyperinvariant subspaces. Hence the inverse image of each of the sets in Theorem~\ref{thm:X} under $f$ is the set of all trees with an infinite branch. This set is not coanalytic. So none of the sets in the theorem is coanalytic, and in particular none of them is a Borel set.
\end{proof}

Corollary~\ref{cor:B} holds for these spaces $X$ with the same proof, where the closed subspaces of $X$ carry the Effros Borel structure; for~(b) and~(c) we use that the sets in Theorem~\ref{thm:X} are not coanalytic.

\section{Computable operators}\label{sec:comp}

The construction of Section~\ref{sec:operator} is effective. We formulate this for the lattice $L=\{\bot,\top\}$, for which the nontrivial elements of $\Lat T$ are the spaces $\HH_x$, $x\in[\tau]$.

\begin{theorem}\label{thm:comp}
Let $L=\{\bot,\top\}$. There is an algorithm that computes, from $i,j\ge1$, $k\in\N$ and the characteristic function of a tree $\tau$, a complex number with rational real and imaginary parts whose distance from $\ip{Te_j}{e_i}$ is at most $2^{-k}$, where $T=T^\tau$ is a quasinilpotent contraction on $\ell^2$ with the properties~(a)--(c) in Theorem~\ref{thm:D}. Moreover, there is an algorithm that computes $x\in[\tau]$ from the characteristic function of $\tau$ and from the matrix of the orthogonal projection onto the subspace $\HH_x$ of $\ell^2$.
\end{theorem}

Here infinite objects are given by algorithms or oracles that provide the values of a function, or approximations of the entries of a matrix with any prescribed precision. The operator $T^\tau$ need not be equal to the operator $T_\tau$ of Theorem~\ref{thm:D}, because the space $\HH$ of Section~\ref{sec:operator} will be identified with $\ell^2$ in a different way.

\begin{proof}
Let $\mathbb F$ be the field of all real algebraic numbers. We consider only levels $(E,S)$ such that $E$ is a space $\C^N$ with the usual inner product, every block has a basis whose elements have algebraic coordinates, and the entries of the matrix of $S$ are algebraic; these are the complex numbers whose real and imaginary parts belong to $\mathbb F$. Such a level is described by finitely many data, and $(E_0,S_0)$ is of this kind. We assume that the enumeration in Section~\ref{sec:trees} is computable. Then the finite sets $\mathsf B_n$ and $\tau\cap\mathsf D_n$, the lattices $\cL_n$, the sets $\cA_{n+1}$ and the maps $\varphi_\alpha$ can be computed from $n$ and from the characteristic function of $\tau$. Let $(E_n,S_n)$ be known and of this kind. We use the theorem of Tarski \cite{Tar51}. There is an algorithm that decides whether a sentence of the first-order language of ordered fields with parameters in $\mathbb F$ is true in $\R$, and if a sentence of the form $\exists\xi_1\cdots\exists\xi_l\,\psi$ is true in $\R$, then such $\xi_1,\dots,\xi_l$ exist in $\mathbb F$. The condition on $c_n$ in~\eqref{eq:cn}, the condition on $\beta_n$ in~\eqref{eq:betan} and the condition that $\Lambda$ is an upper bound for the numbers in the definition of $\Lambda_n$ can be expressed by such sentences for given rational numbers $c_n$, $\beta_n$ and $\Lambda$. So we find rational numbers with these properties by a search, and in the construction we can replace $\Lambda_n$ by the rational upper bound. Then $\varepsilon_n$ is rational. Now let $N'\ge1$, and let $C$ and $\mu$ be positive rational numbers; if part~(f) of Proposition~\ref{prop:step} is used in the step from $E_n$ to $E_{n+1}$, let $\varpi$ be another one. The statement that there are a level $(E',S')$ over $\cL_{n+1}$ with $E'=\C^{N'}$ whose blocks have a larger dimension than those of $E_n$, and isometries $I_\kappa$ whose ranges are orthogonal to each other and do not span $E'$, that satisfy (a)--(e) and, if it is used,~(f) of Proposition~\ref{prop:step} can be expressed by a sentence of this kind; for~(b) note that $S'^{N'}=0$, so that it suffices to consider polynomials $q$ of degree less than $N'$. We go through all $N'$, $C$, $\mu$ and $\varpi$ until this sentence is true. This happens after finitely many steps by Proposition~\ref{prop:step}, where $C$ can always be increased and $\mu$ and $\varpi$ can be decreased. Then a search among the elements of $\mathbb F$ gives $(E_{n+1},S_{n+1})$ and the isometries $I_\kappa$. In this way all levels can be computed.

Let $e_1,e_2,\dots$ be an orthonormal basis of $\HH$ such that for every $n$ the first $\dim E_n$ elements form a basis of $E_n$; the basis of $E_n$ is extended to a basis of $E_{n+1}$ by the method of Gram and Schmidt. We identify $\HH$ with $\ell^2$ by means of this basis. If $i,j\le\dim E_n$, then $|\ip{Te_j}{e_i}-\ip{S_ne_j}{e_i}|\le\gamma_n\le2^{-n-5}$ by~\eqref{eq:T}. This proves the first statement.

For the second statement we add further numbers to the list in the definition of $\Lambda_n$: for every $t\in\tau\cap\mathsf B_n$ and every $s\in\tau\cap\mathsf D_n$ with $s\ne t$ the number $\|p_n(v)-\Phi_n(s)\|^{-1}$, where $V_n(t)=\{v\}$. Note that $\Phi_n(s)$ is the mean of the projections $p_n(v')$, $v'\in V_n(s)$. If it were equal to $p_n(v)$, then all these projections would be equal to $p_n(v)$, because projections are extreme points of the set of all operators $A$ with $0\le A\le1$; but this is impossible by Lemma~\ref{lem:lattice}(c). So these numbers are finite. Let $x\in[\tau]$, $t\in\tau\cap\mathsf B_n$ and $V_n(t)=\{v\}$. If $t\seg x$, then $r_n(x)=t$, and by Lemma~\ref{lem:Phi}(b) the norm of $P_nP_x-p_n(v)$ on $E_n$ is at most $2\gamma_n\le\frac1{16}\Lambda_n^{-1}$. If $t$ is not an initial segment of $x$, then $s=r_n(x)\ne t$, and this norm is at least $\|\Phi_n(s)-p_n(v)\|-2\gamma_n\ge\frac{15}{16}\Lambda_n^{-1}$. So we can decide which of the two cases occurs if we know the entries of the matrix of $P_x$ with a sufficient precision. Hence the initial segments of $x$ can be computed one after the other.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:E}]
By a theorem of Kleene \cite{Kle55} there is a computable tree $\tau$ that has infinite branches, but no hyperarithmetic infinite branch; see also \cite{Sac90}. The operator $T=T^\tau$ of Theorem~\ref{thm:comp} is computable, and its nontrivial closed invariant subspaces are the spaces $\HH_x$, $x\in[\tau]$. If the orthogonal projection onto $\HH_x$ were hyperarithmetic, then $x$ would be hyperarithmetic, since it can be computed from this projection. This is a contradiction.
\end{proof}

If $(\tau_e)_{e\in\N}$ is a computable sequence of trees, then $(T^{\tau_e})$ is a computable sequence of operators, and $T^{\tau_e}$ has a nontrivial closed invariant subspace if and only if $\tau_e$ has an infinite branch. By a theorem of Kleene the set of all $e$ for which $\tau_e$ has an infinite branch can be a complete $\Sigma^1_1$ set of natural numbers. So there is no algorithm that decides for computable operators whether they have a nontrivial closed invariant subspace, and this remains true if the algorithm can use an oracle for all arithmetical questions, or any hyperarithmetic oracle.

\begin{remark}
As for other problems of this kind there are instances that cannot be decided in a given formal theory. If the theory ZFC is consistent, there is an explicit algorithm for the matrix of a quasinilpotent operator $T$ such that in ZFC one can neither prove nor refute that $T$ has a nontrivial closed invariant subspace. To see this, let $\forall k\,\theta(k)$ be a statement with a decidable property $\theta$ of natural numbers that can be neither proved nor refuted in ZFC; it exists by the theorem of G\"odel and Rosser. Let $\tau$ be the tree of all finite sequences $(0,\dots,0)$, of any length $l$, such that $\theta(k)$ holds for all $k<l$. By the proof of Theorem~\ref{thm:comp}, which can be carried out in ZFC, the operator $T^\tau$ has a nontrivial closed invariant subspace if and only if $\theta(k)$ holds for all $k$.
\end{remark}

\section{Questions}\label{sec:questions}

\begin{question}
For which separable Banach spaces $X$ do the operators on $X$ with a nontrivial closed invariant subspace form a Borel set? Does the conclusion of Theorem~\ref{thm:X} hold for $L^1[0,1]$, for $c_0$ and for the spaces $\ell^p$ with $1\le p<\infty$, $p\ne2$?
\end{question}

The method of Section~\ref{sec:banach} does not apply to these spaces: a Banach space through which a noncompact operator on $\ell^2$ factors has a complemented subspace isomorphic to $\ell^2$, see \cite{Mar26}. On the other hand, there are infinite-dimensional separable Banach spaces $X$ on which every operator is the sum of a multiple of the identity and a compact operator \cite{AH11}; from a real space with this property one obtains a complex one by complexification. On such a space every operator has a nontrivial closed invariant subspace by \cite{AS54}.

\begin{question}
By the theorem of Lomonosov \cite{Lom73} an operator on $\ell^2$ that is not a multiple of the identity and commutes with a nonzero compact operator has a nontrivial hyperinvariant subspace. The set of all operators that commute with a nonzero compact operator is analytic. Is it a Borel set?
\end{question}

\begin{question}
The set of all reflexive operators on $\ell^2$ belongs to the class $\boldsymbol\Pi^1_2$ of the projective hierarchy. Is it complete in this class?
\end{question}

\begin{question}
How complicated is the equivalence relation on $\cB(\ell^2)$ for which $T$ and $T'$ are equivalent if and only if the lattices $\Lat T$ and $\Lat T'$ are isomorphic?
\end{question}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full
responsibility for its content.

\bibliographystyle{amsplain}

\begin{thebibliography}{10}

\bibitem{AH11}
Spiros~A. Argyros and Richard~G. Haydon, \emph{A hereditarily indecomposable
  {$\mathcal L_\infty$}-space that solves the scalar-plus-compact problem},
  Acta Math. \textbf{206} (2011), no.~1, 1--54.

\bibitem{AS54}
N.~Aronszajn and K.~T. Smith, \emph{Invariant subspaces of completely
  continuous operators}, Ann. of Math. (2) \textbf{60} (1954), 345--350.

\bibitem{AG74}
Edward~A. Azoff and Frank Gilfeather, \emph{Measurable choice and the invariant
  subspace problem}, Bull. Amer. Math. Soc. \textbf{80} (1974), no.~5,
  893--895.

\bibitem{Bos02}
Beno{\^\i}t Bossard, \emph{A coding of separable {B}anach spaces. {A}nalytic
  and coanalytic families of {B}anach spaces}, Fund. Math. \textbf{172} (2002),
  117--152.

\bibitem{A5}
{Claude (Anthropic)}, \emph{A counterexample to the invariant subspace problem
  on $\ell^2$}, Preprint, hexagon:2612.00240v1, 2 December 2026,
  \url{https://hexagonmath.org/2612.00240v1}; also
  \url{https://github.com/anthropics/formal-math}, project
  \texttt{isp-hilbert-spaces}, 2026.

\bibitem{GMM21b}
S.~Grivaux, {\'E}.~Matheron, and Q.~Menet, \emph{Linear dynamical systems on
  {H}ilbert spaces: Typical properties and explicit examples}, vol. 269, Mem.
  Amer. Math. Soc., no. 1315, American Mathematical Society, Providence, RI,
  2021.

\bibitem{GMM21a}
Sophie Grivaux, {\'E}tienne Matheron, and Quentin Menet, \emph{Does a typical
  $\ell_p$-space contraction have a non-trivial invariant subspace?}, Trans.
  Amer. Math. Soc. \textbf{374} (2021), 7359--7410.

\bibitem{Kau84}
R.~Kaufman, \emph{Representation of {S}uslin sets by operators}, Integral
  Equations Operator Theory \textbf{7} (1984), no.~6, 808--814.

\bibitem{Kec95}
Alexander~S. Kechris, \emph{Classical descriptive set theory}, Graduate Texts
  in Mathematics, vol. 156, Springer, New York, 1995.

\bibitem{Kle55}
S.~C. Kleene, \emph{Hierarchies of number-theoretic predicates}, Bull. Amer.
  Math. Soc. \textbf{61} (1955), no.~3, 193--213.

\bibitem{LT77}
Joram Lindenstrauss and Lior Tzafriri, \emph{Classical {B}anach spaces {I}.
  {S}equence spaces}, Ergebnisse der Mathematik und ihrer Grenzgebiete,
  vol.~92, Springer, Berlin, 1977.

\bibitem{LG26}
Hantao Liu and Qing Guo, \emph{Finite lattices of invariant subspaces of a
  single quasinilpotent operator}, 2026, Manuscript dated 17 December 2026,
  with a Lean formalization; GitHub repository
  \url{https://github.com/liushanshan999/invariant-subspace-lattices}.

\bibitem{Lom73}
V.~I. Lomonosov, \emph{Invariant subspaces for the family of operators which
  commute with a completely continuous operator}, Funct. Anal. Appl. \textbf{7}
  (1973), 213--214.

\bibitem{Mar26}
Lee Marshall, \emph{From {$\ell^2$} to every {B}anach space with a complemented
  {H}ilbert subspace: transitive operators by factorization}, 2026, Preprint,
  version 1, December 2026; \url{https://doi.org/10.5281/zenodo.24990976}.

\bibitem{RR73}
Heydar Radjavi and Peter Rosenthal, \emph{Invariant subspaces}, Ergebnisse der
  Mathematik und ihrer Grenzgebiete, vol.~77, Springer, Berlin, 1973.

\bibitem{Sac90}
Gerald~E. Sacks, \emph{Higher recursion theory}, Perspectives in Mathematical
  Logic, Springer, Berlin, 1990.

\bibitem{Tar51}
Alfred Tarski, \emph{A decision method for elementary algebra and geometry},
  2nd ed., University of California Press, Berkeley and Los Angeles, 1951.

\bibitem{Tom26c}
Tejasvi~Singh Tomar, \emph{Compact lattices of invariant subspaces}, 2026,
  Preprint, version 3, December 2026;
  \url{https://doi.org/10.5281/zenodo.25581438}.

\bibitem{Tom26d}
\bysame, \emph{Operators with a prescribed space of invariant subspaces}, 2026,
  Preprint, December 2026; \url{https://doi.org/10.5281/zenodo.25548935}.

\bibitem{Yah09}
Mohammed Yahdi, \emph{A coanalytic rank on super-ergodic operators}, 2009,
  Preprint, \url{https://arxiv.org/abs/0912.5389}.

\bibitem{YR26}
Wei Yuan and ZiYi Ren, \emph{Abelian {K}adison--{S}inger algebras with
  prescribed spaces of atoms}, 2026, Preprint, hexagon:2612.04896v1, 20
  December 2026; \url{https://hexagonmath.org/2612.04896v1}.

\end{thebibliography}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}